\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=27mm,bottom=27mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,69,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Qian Peng and Peiwei Wu},
  pdftitle={The Bolthausen--Sznitman coalescent in exact-size Brunet--Derrida systems},
  bookmarksnumbered=true]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}

\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\dto}{\xrightarrow{\ \mathrm{d}\ }}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\sect}[1]{Section~\ref{sec:#1}}
\title{\vspace{-2.3em}\bfseries\LARGE The Bolthausen--Sznitman coalescent in\\[2pt]
exact-size Brunet--Derrida systems}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{December 26, 2026}

\begin{document}
\maketitle
\vspace{-1.1em}

\begin{abstract}
In a branching random walk retaining the $N$ rightmost children,
the genealogy of a fixed uniform sample converges on the $(\log N)^3$
scale to the Bolthausen--Sznitman coalescent if the walk has an
interior critical tilt and the family size has a moment of order
$p>1$. We start from a point and prove finite-dimensional convergence
with uniform tie breaking and resampling on shortage. Family sizes
$\xi$ are iid with mean $m>1$, and the iid steps $X$ are independent
of them. For $\kappa(u)=\log(m\E e^{uX})$ we require a positive
interior minimizer $\theta$ of $\kappa(u)/u$ with $\kappa''(\theta)>0$.
The coalescent speed is $\pi^2\theta^2\kappa''(\theta)$ for both lattice
and nonlattice steps and $2\pi^2$ for rate-one binary Brownian branching with
leftmost deletion. Ancestral cuts may start at
$\lceil 2(\log N+3\log\log N)^2\rceil$.
Without the power moment, even standard Gaussian steps allow multiple
subsequential speeds. We construct a single offspring law satisfying
$\E[\xi(\log\xi)^q]<\infty$ for $0\le q<2$ but not for $q=2$.
For this law every finite speed $c\ge 2\pi^2\log\E\xi$ occurs along a
subsequence depending only on $c$. Rare large families change the
principal eigenfunction that determines the speed.
\end{abstract}

\section*{The sampled genealogy}
\addcontentsline{toc}{section}{The sampled genealogy}

A particle near the front of a branching population can leave many
descendants. Under selection by rank, the descendants of one family
compete with those of every other family for the same $N$ places.
To determine the genealogy of a uniform sample, one must therefore track
how the same families are represented both near the front and among the
particles exposed to deletion. We study this question for two systems
whose population size is always exactly $N$.

\subsection*{Models and sampling}
In the \emph{$N$-BRW}, each parent at $y$ is replaced by a family of
$\xi$ children at $y+X_j$. Family sizes are independent copies of a
nonnegative integer variable with mean $1<m=\E\xi<\infty$.
All displacements are independent copies of a real variable $X$,
independent also of the counts. Retain the $N$ rightmost children,
using fresh iid continuous keys at ties, independent of
reproduction, ancestry and all auxiliary marks.

If fewer than $N$ children are born, resample the generation until
there are enough. For the proof we use the capped process that keeps
all children on a shortage and assigns an arbitrary partition array
if any shortage occurs. To couple the conventions choose $b>0$ small
enough that $\rho=e^b\E e^{-b\xi}<1$, using the right derivative
$1-m$ at zero. Up to the first shortage there are $N$ parents.
The probability of a shortage in $n$ steps is therefore at most
$n\rho^N$ by the exponential Markov inequality. This tends to zero
on every horizon below. Conditioning on no shortage gives the same
limit. We always take free offspring expectations before imposing any
future restriction.

In the \emph{$N$-BBM}, particles move as independent standard Brownian
motions and split in two at their current position at rate one.
Remove one leftmost particle immediately at every split, resolving
ties independently of the test marks.

For the walk let $\kappa(u)=\log(m\,\E e^{uX})$. Assume there is
$\theta>0$ in an open interval of finiteness of $\kappa$ with
\[
   \theta\kappa'(\theta)=\kappa(\theta),\qquad
   a=\theta^2\kappa''(\theta)>0 .
\]
Strict convexity makes $\theta$ the unique positive interior minimizer
of $\kappa(u)/u$, since the derivative of $u\kappa'(u)-\kappa(u)$ is
$u\kappa''(u)$. We need no raw moment of the negative part of $X$.
For Brownian motion take $\kappa(u)=1+u^2/2$, $\theta=\sqrt 2$ and $a=2$.
In both models put
\[
 \alpha=\pi^2a,\qquad L=\log N,\qquad D=L+3\log L,\qquad
 n_0=\lceil 2D^2\rceil .
\]
Start all $N$ particles at zero, or equivalently at any common point.
Use the first $n_0$ units of time to prepare the population.

At a deterministic terminal time $\tau_N$, take one ordered uniform
sample of $k$ distinct particles, independently of the forest given
the population. Write $\Pi_N(s)$ for the partition of $\{1,\ldots,k\}$
in which two labels agree if their ancestors at time $s\le\tau_N$ are
the same particle. All cuts refer to this one draw.

Let $(\Pi(t))_{t\ge0}$ be the standard Bolthausen--Sznitman coalescent on
$k$ labels, started from singletons \cite{BS,Pitman}. While there are $b$
blocks, the rate at which a specified set of $j$ blocks merges, with all
other blocks unchanged, is
\begin{equation*}\tag{R}\label{eq:rate}
 I_{bj}=\int_0^1 x^{j-2}(1-x)^{b-j}\,dx
 =\sum_{r=0}^{b-j}\frac{(-1)^r\binom{b-j}{r}}{j-1+r}
 =\frac{(j-2)!(b-j)!}{(b-1)!},\qquad 2\le j\le b .
\end{equation*}
The last identity follows by integration by parts. Thus the total rate
for a merger of size $j$ is $b/[j(j-1)]$, and the total jump rate is
$b-1$. In particular a pair coalesces at unit rate.

\begin{theorem}[Integer terminal time]\label{thm:integer}
For the walk assume $\E\xi^p<\infty$ for some $p>1$.
In either model fix $k\ge1$ and $0<T<\infty$. Take
$\tau_N=n_0+\lceil TL^3\rceil$. For any finite list of deterministic
integer cuts $s_{N,j}\in[n_0,\tau_N]$ satisfying
$(\tau_N-s_{N,j})/L^3\to t_j\in[0,T]$, we have
\[
 \big(\Pi_N(s_{N,j})\big)_{j=1}^d
          \dto \big(\Pi(\alpha t_j)\big)_{j=1}^d .
\]
The same holds for any integer $\tau_N$ with
$(\tau_N-n_0)/L^3\to T$. The oldest cut may equal $n_0$.
If the displacement law of the walk is supported on no affine lattice,
the conclusion holds also for any nonanticipating tie rule independent
of the test marks.
\end{theorem}

\begin{theorem}[Continuous terminal time]\label{thm:continuous}
For the $N$-BBM the conclusion of Theorem~\ref{thm:integer} holds for
real deterministic $\tau_N=n+v_0$, where $n$ is an integer,
$0\le v_0<1$ may depend on $N$, and $(\tau_N-n_0)/L^3\to T$.
The cuts may be arbitrary real deterministic times in $[n_0,\tau_N]$
with the indicated limiting ages. In particular one may take
$\tau_N=n_0+TL^3$ and $s_{N,j}=\tau_N-t_jL^3$.
\end{theorem}

One unit of standard coalescent time corresponds to
\[
 \frac{L^3}{\alpha}
 =\frac{L^3}{\pi^2\theta^2\kappa''(\theta)},
 \qquad\text{equal to }\frac{L^3}{2\pi^2}\text{ for the }N\text{-BBM}.
\]

The walk assertion includes empty families, infinite count variance
and singular displacement laws, both on and off affine lattices.
In particular, the deterministic choice $\xi=2$ gives the binary walk
with $m=2$. The clock has no periodic multiplier. Section~\ref{sec:ties}
shows why independence from the marks alone is insufficient on a lattice.

\begin{theorem}[Two cubic clocks for one offspring law]\label{thm:failure}
There is a fixed law with $\xi\ge2$ and $\E[\xi(\log\xi)^q]<\infty$
for every $0\le q<2$, and with independent standard Gaussian
displacements, such that the probability that a uniform pair sampled
at $n_0+\lfloor L^3\rfloor$ has a common ancestor at $n_0$ has two
distinct subsequential limits
\[
  1-e^{-\pi^2 a}\quad\text{and}\quad 1-e^{-\alpha_U(a)},\qquad
  a=2\log\E\xi,\quad \alpha_U(a)>\pi^2a ,
\]
where $\alpha_U$ is given by \eqref{eq:4}.
\end{theorem}

Thus the bare $L\log L$ condition on the count cannot guarantee even
a common pair limit at one positive cubic age. No change of the constant
in a putative exponential pair law repairs this failure. We leave open
whether $\E[\xi(\log^+\xi)^2]<\infty$ suffices. This logarithmic second
moment is distinct from the ordinary second moment, which already falls
within Theorem~\ref{thm:integer}.

The two limits can be embedded in a continuum of sampling laws.
Even a prescribed moment just below the logarithmic second moment
cannot by itself restore convergence.

\begin{theorem}[Subsequential speeds]\label{thm:speeds}
Let $g_*:\{2,3,\ldots\}\to[0,\infty)$ satisfy
$g_*(n)=o((\log n)^2)$. With standard Gaussian displacements there
is a single law of $\xi\ge2$ with
\[
 \E[\xi g_*(\xi)]<\infty,\qquad
 \E[\xi(\log\xi)^q]<\infty\quad(0\le q<2),\qquad
 \E[\xi(\log\xi)^2]=\infty
\]
such that for every finite $c\ge 2\pi^2\log\E\xi$ there is a
subsequence of population sizes along which the joint partition
conclusion of Theorem~\ref{thm:integer} holds with speed $c$.
The subsequence depends on $c$ alone once the law is fixed.
\end{theorem}

We do not exclude other subsequential limits. The construction first
varies the size and frequency of the rare families to vary the
eigenfunction. Only then do we choose the population sizes, so no
estimate uniform over these perturbations is needed.

\subsection*{Selection, absorption and ancestry}
Brunet, Derrida, Mueller and Munier \cite{BDMM06,BDMM07} predicted
a cubic logarithmic time scale for genealogies in a class of noisy
travelling waves. Their prediction also specifies the coefficient
\cite[Eq.~(94)]{BDMM07}. For $c(u)=\kappa(u)/u$, criticality gives
$\theta^3c''(\theta)=\theta^2\kappa''(\theta)$, so the predicted pair time scale
is exactly $L^3/\alpha$. Their solvable exponential model has a
logarithmic scale. The two selection rules considered here appear
in Berestycki's formulation \cite[Sections~9.1.1 and~9.1.3, Conjecture~86]{JB}.

Berestycki, Berestycki and Schweinsberg
\cite[Theorem~3]{BBS} obtained Bolthausen--Sznitman genealogies for
near-critical branching Brownian motion with absorption. In that model
particles die on reaching a prescribed barrier and the population size
fluctuates. Here the order statistic that enforces the cap depends on
the offspring themselves. A comparison of the two population profiles
alone cannot identify which particles share an ancestor.

For binary branching walks with selection, B\'erard and Gou\'er\'e
\cite[Theorem~1]{BG} proved the leading correction to the speed under their moment
assumptions. Eriksson \cite[Theorem~1]{Eriksson} gives a more precise
speed estimate for bounded steps. We adapt the control of returns
from the upper part of the strip in Section~\ref{sub:concentration}.
Mallein \cite[Theorem~1.1]{Mallein} treats the speed for a stable
spine under a tail condition on weighted reproduction. The question
here is how large families affect the probability of shared descent. For the hard
Brownian system, Maillard
\cite[Theorem~1.1]{Maillard} obtained a limit for centred empirical
quantiles on the cubic time scale from an independent sine-exponential initial cloud.
Berestycki and Zhao \cite[Theorem~1.11]{BZ} proved survival of high
initial lines for a positive multiple of that scale under a condition
on the starting configuration. Tracking all the families in a single
sample requires more information than either the position of a
quantile or survival of a given line.

Stone's manuscripts of 22 December 2026 give closely related hard-selection
genealogy results. His stationary walk theorem \cite{StoneBRW} and its
deterministic-start companion \cite{StoneStart} include arbitrary
displacement supports, random nonempty families and dependent siblings.
They assume all count moments and all absolute exponential moments of
the critically tilted displacement. The companion allows general
deterministic starts with a common phase when required, after a
burn-in $B_N=O(L^2\log L)$. This bound alone does not place $n_0$ beyond
$B_N$. His Brownian theorem \cite{StoneBBM} gives the same $2\pi^2$ speed
on windows after such a burn-in and treats stationary merger-time
moments. See also the results on ranked frequencies \cite{StonePop}
and the discrete coalescence tails under additional structural
hypotheses \cite{StoneTail}.

We work from a point start with a specified first cut. For the walk we
use independent displacements, allow empty families and need only one
count moment above one and a local tilt neighbourhood. Theorem~\ref{thm:failure}
isolates the effect of the count tail with the displacement law held
Gaussian. Our arguments are independent of Stone's estimates. We make
no assertion about stationary starts or uncensored mean merger times
under our hypotheses.

The limiting sampling calculation uses the relation between stable
subordinators, Poisson--Dirichlet partitions and the genealogy of
continuous-state branching processes \cite{PY,BLG}. We derive the
transition on inherited colours directly from the two selection rules.
In particular, we compute the time constant within the selected systems.

\subsection*{Why keep the parent maps?}
Order ranks from the right. Let $a_{s,t}$ map each rank at time $t$
to its ancestral rank at $s$. Then $a_{r,t}=a_{r,s}\circ a_{s,t}$.
For $D_i=|a_{s,t}^{-1}(i)|$, the probability, conditional on the forest,
of a particular ordered assignment of the sample at $t$ to earlier
ranks with multiplicities $r_i$ is
\[
 \frac{\prod_i (D_i)_{r_i}}{(N)_k},\qquad
 (d)_j=d(d-1)\cdots(d-j+1),\quad (d)_0=1 .
\]
The family sizes in this formula must be computed after composition.

For example, number four ranks from zero and fix the earlier map
$(1,1,2,2)$. For the later map compare the uniform mixtures of the two
maps in each row,
\[
 \begin{array}{cc}
 (0,0,2,2) & (1,1,3,3)\\
 (0,0,1,1) & (2,2,3,3).
 \end{array}
\]
Randomly permute the terminal coordinates. Both mixtures give the
same marginal distribution for one line, the same family sizes and
pair coincidence probability $1/3$. In the first row the two occupied
ranks have distinct earlier parents. In the second row they have one
common parent. After composition the two pair probabilities are
therefore $1/3$ and $1$. The example concerns the information carried
by the maps. Neither mixture is assumed to be a transition law.

\subsection*{Route of the proof}
At each cut we append an independent mark to the colour of every
particle. Descendants inherit the whole word. A uniform terminal draw
then records all the cuts at once, up to a collision probability that
vanishes as the alphabet grows.

The key comparison concerns two ways of weighting a colour. One
weights descendants near the front by their reproductive potential.
The other simply counts the particles exposed to deletion.
Sections~\ref{sec:strip}--\ref{sec:prep} construct the tilted profile
and control returns to the selection edge. Sections~\ref{sec:wave}--\ref{sec:product}
match a critical wave to the interior eigenfunction. For singular
steps we smooth the wave and estimate the error in its equation.
The shift of the upper zero supplies the clock, but the lower edge
contributes on the same scale.

Sections~\ref{sec:lower}--\ref{sec:genealogy} show how inheritance over
many diffusive times makes that lower-edge contribution common to all
colours. Interval tests on reversed surviving paths allow a threshold
chosen after seeing the offspring. A normalized product then cancels
the common term and identifies the joint sample law.
We carry a second, scale-dependent reproduction law through this
argument. Its rare families change the interior operator.
Section~\ref{sec:counter} uses that change at separated scales to
construct a single fixed law and then to realize the speeds of
Theorem~\ref{thm:speeds}. Sections~\ref{sec:ties}--\ref{sec:examples}
examine ties, short windows and examples. Section~\ref{sec:formal}
describes the formalized parts of the argument.

\section{A second experiment and its principal eigenfunction}\label{sec:strip}

We use \emph{experiment I} for either fixed model of Theorem~\ref{thm:integer},
observing the Brownian system first at integer times. In both cases
the free tree is the tree grown without selection. Its descendants
over a unit of time form one family. In \emph{experiment II} fix a bounded integer law $\xi_0\ge2$
of mean $m_0$ and take $X$ standard Gaussian. Choose a smooth nonnegative
function $w$ of integral one supported in $[4/5,9/10]$, positive in its
interior. For example normalize $\exp[-1/(1-(20u-17)^2)]$ there
and extend by zero. Put $U(y)=\int_{-\infty}^y w(u)\,du$. In I use $w=U=0$.
In II set $m_D=m_0/(1-D^{-2})$. Independently of the ordinary
children, add a batch of size $k_D(u)$ according to
\begin{equation}\label{eq:1}
 k_D(u)=\lfloor e^{D(1-u)}/D\rfloor,\qquad
 \Pr(\text{batch with parameter in }du)
       =\frac{m_D w(u)}{D^2 k_D(u)}\,du .
\end{equation}
With the remaining probability add no batch. For large $D$ this is a
probability law and its mean total size is exactly $m_D$. The batch
parameter ranges over $[4/5,9/10]$ only. Every child,
including a batch child, has its own independent displacement. In I set
$m_D=m$ for the walk and use the fixed Brownian cumulant for the
$N$-BBM. For the walk in either experiment use $\kappa_D,\theta_D,a_D$ computed with
$m_D$. Write $a=\lim a_D$. In II the Gaussian cumulant gives
$\theta_D=\sqrt{2\log m_D}$ and $a_D=2\log m_D=a+O(D^{-2})$.
The fixed base law in II can have very large support. All limits for II
first keep that law fixed.

For a walk use single-step critical coordinates
$V=\theta_D X-\kappa_D(\theta_D)$.
The tilted law $\nu_D(dz)=m_D e^z\Pr(V\in dz)$ is centred, has variance
$a_D$ and a uniform exponential moment of $|z|$ near zero. Write $W\sim
\nu_D$. In II, $V\sim\mathcal N(-a_D,a_D)$ and $W\sim\mathcal N(0,a_D)$.

For the Brownian case put $\theta_D=\sqrt2$, $\kappa_D=\kappa$,
$a_D=2$. If $V_j$ are the critical displacements of all the leaves
of a free unit tree, the corresponding law is
$\nu_D(dz)=\E\sum_j e^{V_j}\delta_{V_j}(dz)=\mathcal N(0,2)(dz)$.
Indeed, conditional on the Yule tree each marginal is distributed
as $\sqrt2 B_1-2$ for standard Brownian motion $B$, and the mean leaf
count is $e$. The displacements of two leaves generally share a path
segment. We retain this dependence throughout.

Let $\Lambda_D,\phi_D$ be the lowest eigenvalue and positive eigenfunction
of
\begin{equation}\label{eq:2}
 -\frac{a_D}{2}\phi_D''+U\phi_D=\Lambda_D\phi_D,\qquad
 \phi_D(0)=\phi_D(1)=0,\qquad \phi_D'(1)=-1.
\end{equation}
Use $\Lambda,\phi$ for their limits and $I=\int_0^1\phi^2$. In I,
$\phi(y)=\sin(\pi y)/\pi$, $\Lambda=\pi^2a/2$. For either experiment put
\[
 v=\Lambda_D/D^2,\qquad
 x=3\log L+\theta_D X_{\rm pos}(n)-n\kappa_D(\theta_D)+vn,\qquad
 \mu_n=\sum_j e^{x_j-D}\delta_{x_j}.
\]
Here $X_{\rm pos}(n)$ is the physical position. We write
$\mu(f)=\int f\,d\mu$ and restrict the sum to colour $i$ for $\mu^i$.
The initial mass is one. The offset accounts for the factor
$Ne^{-D}=L^{-3}$, the order of a diffusive transition between two
fixed bins next to the lower edge. The drift $v$ cancels the leading
Dirichlet eigenvalue. Free weighted expectations propagate by
\begin{equation}\label{eq:3}
                 \mathcal K f(x)=e^v\E f(x+W+v).
\end{equation}
This follows by summing over children at one step and then iterating,
also for path restrictions. For Brownian motion we may test the
continuous path. Conditioning on the free tree and changing Gaussian
measure give, over a time interval of length $\Delta$,
\[
 \mathcal K_\Delta f(x)=e^{v\Delta}\E f(x+\sqrt2 B_\Delta+v\Delta).
\]
In II, deleting a whole batch according to its parameter and its parent's position multiplies \eqref{eq:3} by the corresponding
retained fraction of the \emph{mean} family size.

We will obtain the coalescent rate
\begin{equation}\label{eq:4}
 \alpha_U=\frac{a}{2I}+\frac{\int_0^1 w\phi^2}{I}
          =\frac{a\phi'(0)^2}{2I}
          =\frac{a\int_0^1(\phi')^2+\int_0^1(1-y)w(y)\phi(y)^2\,dy}{I}.
\end{equation}
To obtain the second expression multiply \eqref{eq:2} in the limit by $\phi'$ and
integrate. For the last use $(1-y)\phi'$ and the energy identity. More explicitly,
put $J=\int_0^1(\phi')^2$. The two integrations by parts give
\[
 \frac a2(\phi'(0)^2-1)=\int_0^1 w\phi^2,\qquad
 \frac a2\phi'(0)^2=aJ+\int_0^1(1-y)w\phi^2 .
\]
Thus $\alpha_U$ is the derivative of the principal eigenvalue
when the left endpoint moves to the right with the right endpoint fixed,
as the boundary variation in Section~\ref{sub:vary} will also show.
The Dirichlet Poincar\'e inequality gives $\alpha_0=\pi^2 a$ and
$\alpha_U>\pi^2a$ in II. The strict inequality follows already from
the positive last integral. This calculation will be used only after
identifying the coefficient of $\log\lambda$ in the product drift.

\begin{proposition}[A scale-dependent family]\label{prop:triangle}

In experiment II with the base law held fixed as
$N\to\infty$, the joint partition conclusion of Theorem~\ref{thm:integer} holds with
$\alpha_U$ in place of $\pi^2a$. All cuts, the preparation time and the
sample are as in that theorem.

\end{proposition}

Why does $U$ appear? A particle in the interior at $x=Dy$ has individual
reproductive weight of order $De^{x-D}$. A batch in \eqref{eq:1} multiplies this
by order $e^{D(1-u)}/D$. Batches with $u<y$ can have very large weight and
account for a fraction $U(y)/D^2$ of the linear expectation. They are
usually absent. We have to distinguish the truncation used to locate the
population from the nonlinear product used to compute mergers.

\section{Confinement estimates}\label{sec:location}

Unless a continuous interval is specified, times are integers up to $n_0+TD^3$ with $T$ fixed and
enlarged by a fixed amount when needed. Constants may depend on the base
law and $T$. We write $\cF_t$ for the observed history, including
the marks revealed through $t$, and $\E_t$ for expectation given this
history. For Brownian motion all bounds through an integer $t$ include
only removals up to $t$. Let
\[
 \rho_s=\max((1+s)^{-3/2},L^{-3}),\quad
 \ell_s=\log(L^3\rho_s),\qquad H=D+A,\quad A\ge1 .
\]
In II, for upper estimates, suppress a batch at parent $x$ if
$k_D(u)>e^{D-x+A}/D$. In I suppress nothing. Write $\mathcal K^+$ for
the resulting kernel. For II it has multiplier
\begin{equation}\label{eq:5}
 1-D^{-2}U(x/D)+O((1+A)D^{-3})
\end{equation}
relative to \eqref{eq:3}, uniformly in $x$. Indeed $k_D(u)D=e^{D(1-u)}(1+O(De^{-D/10}))$ on the support. The fraction removed is $D^{-2}$
times the integral of $w$ up to $(x-A)/D$ with an exponentially small
shift. The probability of suppression at this parent is bounded by
\begin{equation}\label{eq:6}
 \frac{C}{D}\int_{u\le (x-A)/D+O(e^{-D/10})}
                 e^{-D(1-u)}w(u)\,du
 \le C e^{-A}D^{-2}e^{x-D}.
\end{equation}
For an inner comparison suppress when $k_D(u)>D^{-M}e^{D-x}$ with
$M$ a large fixed number. Its kernel $\mathcal K^-$ has \eqref{eq:5} with error
$O_M((1+\log D)D^{-3})$ by the same calculation. Over $O(D^2)$ steps
the two products of multipliers differ by a relative $O_{M,A}(\log D/D)$
on every path. Both are bounded between fixed positive constants and one
on this time scale. These are pathwise statements about first moments.

\subsection{Intervals, phases and entrances}\label{sub:interval}

We record the local estimates used here, since total variation smoothing
of translates of the free walk would be false in general.

For $n$ steps of a fixed law of variance $a$ supported on no affine
lattice, the
probability of any interval of fixed bounded length is its length times
the normal density of variance $an$ at an endpoint, centred at the
$n$-step mean, plus $o(n^{-1/2})$, uniformly in translates, lengths and
open or closed ends. For a law on the maximal affine lattice $b+h\mathbb Z$
use the point probabilities on $nb+h\mathbb Z$, with multiplier $h$ and
zero elsewhere. Deterministic shifts translate the allowable set. The same
estimates hold after reflection and for the small additional tilts tending
to zero used below. In II these are immediate for Gaussian increments.

Here are details of the interval version. Berry--Esseen gives a
$C(1+|J|)/\sqrt n$ upper bound on a bounded interval $J$, uniformly also
under all sufficiently small tilts, by the uniform third moment and
variance bounds. For a nonlattice law, convolve the sum with independent
noise of smooth compactly supported characteristic function, at any
fixed positive scale. Such a probability density can be formed by
normalizing the square of a real even Schwartz function with compact
Fourier support. Fourier inversion gives the normal local limit for the
smoothed density. On a compact frequency annulus the characteristic
modulus is strictly below one, uniformly for tilts tending to zero, and
near zero the centred quadratic expansion gives Gaussian domination
after rescaling. Bound the unsmoothed probability above by the probability
for the interval enlarged by $\epsilon$ at both ends, divided by the
probability that the noise has modulus at most $\epsilon$. Bound it below
using the shrunken interval and subtract
$C(1+|J|)\Pr(|\text{noise}|>\epsilon)/\sqrt n$, conditioning on the noise.
Make the noise scale small and then $\epsilon$ small. This includes single
points. The lattice formula follows by inversion on $[-\pi/h,\pi/h]$,
where maximality gives the same strict gap away from zero. This proof
uses two different notions of arithmeticity. The condition
$|\E e^{itW}|=1$ governs allowable points. The equality
$\E e^{itW}=1$ governs the wave in Section~\ref{sec:product}.

Kill at integer times outside $[\ell_{s+j},H]$. For fixed $q>0$ and $1\le n\le qD^2$
the kernel \eqref{eq:3}, also with extra suppression, from $x$ to a unit bin at $y$
in the strip is at most
\begin{equation}\label{eq:7}
 C_q\frac{(1+x-\ell_s)(1+\min(y-\ell_{s+n},H-y))}{(1+n)^{3/2}}
                    e^{-c_q |x-y|/\sqrt{1+n}}.
\end{equation}
One may use the initial upper distance instead, omit either edge factor
replacing it by $\sqrt{1+n}$, or use only the lower constraint and its
distance. Constant floors are allowed. Changing bin width to a fixed
constant changes only constants.

We first prove a half-line survival estimate. Take a centred
increment under a small tilt or reflection and add a deterministic
drift of absolute value at most $C(n^{-1/2}+1/i)$ at step $i$.
The probability of survival to
$m\le n$ above zero from $z\ge0$ is at most $C(1+z)/\sqrt{m+1}$.
Indeed $(z+C_0-e^{-dz})\one_{\{z\ge0\}}=:V_{\rm kill}(z)$ is superharmonic
for the centred killed walk. The full extension loses at least $c_de^{-dz}$
by strict Jensen, and its negative part lies beyond a distance tending to
infinity as $C_0$ increases. Its contribution is $o_{C_0}(1)e^{-dz}$
by the exponential tail for small $d$. Positive drift $h$ costs at most
$(1+d)h$ by starting at $z+h$. For survival probabilities $p_m$ the
surviving expected test is thus at most
$Q_m=V_{\rm kill}(z)+C'\sum_{i\le m}(n^{-1/2}+1/i)p_{i-1}$. Split the endpoint
at $\epsilon\sqrt m$ and use the free interval bound on the last half.
For large $m$ this gives
$p_m\le Q_m/(\epsilon\sqrt m)+C\epsilon p_{\lfloor m/2\rfloor}$.
Take $\sqrt2 C\epsilon<1$. Induction yields $p_m\le C'Q_m/\sqrt{1+m}$,
and iteration for $Q$ costs a bounded product since
$\sum_{i\le n}(n^{-1/2}+1/i)/\sqrt i=O(1)$.

Split into thirds. The initial survival uses the floor relaxation at most
$C/i$. In the last third reverse the increments and start at the upper
end of the terminal bin for a lower constraint, or its lower end for an
upper constraint. Survival is necessary from this favourable end.
Conditioning on both outer thirds leaves a translated interval for the
middle sum. All three bounds multiply. For the off-diagonal estimate, tilt by
$\pm c/\sqrt{1+n}$ towards the endpoint. This yields the exponential
in \eqref{eq:7}, since the extra drift is $O_q(n^{-1/2})$ and the remaining likelihood
cost is bounded. Use exponential tails for bounded $n$.

On a constant strip of width asymptotic to $D$, for times $n/D^2$ in
a compact subset of $(0,\infty)$, from fixed lower distance in $[1,C]$
the mass entering a compact interior interval of positive scaled length
is at least $c/D$. From a compact interior set the mass reaching a
fixed bin a bounded distance above the lower edge is at least $c/D^2$,
provided its lower distance is at least one and its width exceeds the
affine span if applicable.

To prove this, centre the drifted walk by an additional tilt of order $D^{-2}$,
of bounded likelihood cost in the strip. Stop from height $z\in[1,C]$
at exit from $[0,\gamma D)$ or at $\lfloor n/3\rfloor$. Unexited paths
contribute at most $C'\gamma(1+z)$ to the stopped mean by survival.
Negative exits help and overshoots above $2\gamma D$ contribute $o(1)$
by the increment tail. For small $\gamma$ the probability of upper exit
into $[\gamma D,2\gamma D]$ is at least $c/D$. Between compact interior
points the killed probability to a bin of fixed positive width, or to
one compatible lattice point, is bounded below by $c/D$. In fact subdivide
the length into $J$ almost equal pieces, join the points by a line, and
allow intermediate deviations up to $c_1D/\sqrt J$. On each piece the
free lower bound is $c_2\sqrt J/D$ for a fixed bin or compatible point.
Exits in the first half cost $O(J^{-1})\sqrt J/D$ by the maximal inequality
and the remaining free interval bound, and reversal from the favourable
ends treats the second half. Choose large fixed $J$, then sum over
disjoint bins or compatible points at the intervening stages. This
proves the interior assertion and the first entrance estimate. For the
second, expose the last third backwards from the lower end of the terminal
bin in the nonlattice case, or from a compatible point in it on a lattice.
Use the same stopping and interior estimate for the reversed walk to
place that end in a compact interior interval with probability $c/D$.
In the interval case keep the reversed path below the ceiling reduced
by the bin width, so every translated endpoint works. The forward
remaining part must hit the resulting translated bin or compatible
point, at cost at least $c/D$. The multipliers in \eqref{eq:5} and their inner
versions preserve these lower bounds.

For Brownian motion the entrance bounds also hold with continuous
killing. Stop at $0$ or $\gamma D$ before a third of the time as
above. The survival upper bound follows by integer observation, and
the stopped paths have no overshoot. In the interior chaining argument
use the continuous maximal inequality and the free Gaussian density
in each half. Reversing the final third gives the second bound with
the same two factors $D^{-1}$.

\subsection{Long times and upper localization}\label{sub:long}

The factor $e^{vn}$ in the free mean grows exponentially in $D$
over a cubic time interval. To avoid paying it separately, we use a
positive test for which killing compensates the growth.
On $[\ell,H]$ for $0\le\ell\le3\log L$ there is a nonnegative function
$g_\ell$, zero off the interval, with
\begin{equation}\label{eq:8}
 g_\ell\asymp1+\min(x-\ell,H-x),\qquad
 \mathcal K^+g_\ell\le e^{C(1+A)/D^3}g_\ell.
\end{equation}
Its derivative in $\ell$ on the common interior is bounded, and
$g_0=D\phi(x/D)+O_A(1)$ on $[0,H]$, extending $\phi$ by zero here.
The kernel inequality in \eqref{eq:8} is on the strip.
The comparison and inequality constants in \eqref{eq:8} are independent of fixed $A$ for sufficiently large
$D$ depending on $A$.

In I use $k=\pi/(H-\ell+2C_0)$ and $\Psi(z)=\log\E e^{zW}$
near zero. Solve
\[
 \operatorname{Im}\{(1+r+ik)v+\Psi(r+ik)\}=0.
\]
After division by $k$ the derivative in $r$ is $a$ at the origin.
The solution $r=O(D^{-2})$ is smooth in $v,k^2$, and the full-line
eigenfunction $e^{r(x-H)}\sin(k(x-\ell+C_0))/k$ has log eigenvalue
$v-ak^2/2+O(D^{-4})$. Its positive excess is at most $C(1+A)D^{-3}$.

In II solve \eqref{eq:2} on $[(\ell-C_0)/D,(H+C_0)/D]$ with the derivative
normalization at its new upper end. Call the solution $\psi$ and its
eigenvalue $\lambda_*$. Domain monotonicity and smooth dependence give
$\lambda_*\ge\Lambda_D-C(1+A)/D$. Here and below smooth dependence on
the endpoints, diffusion coefficient, and smooth finite parameter
potentials follows by solving from the upper zero with derivative $-1$
and imposing the lower zero. Differentiating in the spectral parameter
and integrating the Wronskian gives a nonzero derivative of the shooting
condition, of absolute value $2\int\psi^2/(a_D|\psi'(\text{left})|)$.
All derivatives used are uniformly bounded on these compact parameter
neighbourhoods. Extend by the ODE outside the interval. Use the first
term $D e^{-v(x-H)/a_D}\psi(x/D)$. The exponential changes the Gaussian
drift to zero and supplies the factor $e^{v-v^2/(2a_D)}$. Taylor expansion
through third order, with vanishing odd centred Gaussian moments, gives
after \eqref{eq:5} the first term times
$1+(\Lambda_D-\lambda_*)/D^2+O((1+A)/D^3)$, with absolute error
$O(D^{-3})$. The fourth derivative of the scaled shape is $O(D^{-3})$
on bounded scaled sets. Off them the ODE gives at most exponential
growth in the scaled coordinate, covered by the Gaussian tail.

In either case subtract $e^{-d(x-\ell)}+e^{-d(H-x)}$ from the first
term and clip to zero outside. The two exponentials have full-line
multipliers greater than $1+c_d$ for small fixed $d>0$ and large $D$,
including \eqref{eq:5}. For clarity, before clipping the formula stays positive
out to a distance tending to infinity with $C_0$ on both sides, since
the endpoint slopes at the padded zeros are bounded away from zero.
Beyond, its negative part at distance $z$ outside is bounded by
$C(1+z)e^{2dz}$ independently of large fixed $C_0$ for large $D$.
For the sine or ODE term the negative part can first occur beyond the
padded zero, from which the derivative bound gives this estimate.
Taking $4d$ within the exponential moment range makes the clipping cost
less than half the two losses, by increasing $C_0$. This proves \eqref{eq:8}.
The derivative in the floor follows by differentiation, since the scaled
endpoint moves by $1/D$ per unit. Comparison with $D\phi$ follows from
the same bounds.

For $2\lceil D^2\rceil\le n\le (T+1)D^3$, the killed $\mathcal K^+$
transition to a unit bin has upper bound
\begin{equation}\label{eq:9}
 C e^{C(1+A)n/D^3}
       (1+x-\ell_s)(1+\min(y,H-y))/D^3 .
\end{equation}
Use forward survival for $\lceil D^2\rceil$ steps and $\sup g_0\le CD$,
then \eqref{eq:8} at zero floor and finally \eqref{eq:7} with the nearer initial edge
on the last $\lceil D^2\rceil$ steps. Relaxing the intervening lower
constraint to zero increases mass.

Let $E_t$ denote no integer height above $H$ and no batch that would
trigger upper suppression in the actual process through $t$. In I the batch condition is
void. All expectations below with an event are multiplied by its indicator.
Up to the first violation one may dominate continuations by free trees
subject to the upper suppression. For $t\ge\lceil D^2\rceil$ and $0\le y\le H$,
\begin{equation}\label{eq:10}
 \E[\one_{E_t}\mu_t([y,y+1])]
 \le C_{A,T}(1+\min(y,H-y))D^{-3}.
\end{equation}
For all times one has
\begin{equation}\label{eq:11}
 \begin{aligned}
 \E[\one_{E_t}\mu_t(e^{-d(H-x)})]
       &\le C_T e^{C(1+A)t/D^3}\rho_t,\\
 \E[\one_{E_t}\mu_t(1)]
       &\le C_T e^{C(1+A)t/D^3}((1+t)^{-1/2}+D^{-1}).
 \end{aligned}
\end{equation}
Indeed the cap gives mass at most $\rho_s$ below $\ell_s$. For a path
ending in the strip sum over its last observation below the floor, plus
paths from the initial point staying above. After each source allow a free
continuation with upper suppression and strip killing. The first entrance
step from below has bounded expected positive excess uniformly, by \eqref{eq:3}
and the bounded floor change. Thus the initial distance in \eqref{eq:7}, \eqref{eq:9} can
be replaced by a constant for these terms, using a trivial bound for one
step. The two sums
$\sum_{s\le t}\rho_s\le C_T$ and
$\sum_{s\le t}\rho_s(1+t-s)^{-3/2}\le C_T\rho_t$
follow by splitting at $t/2$. For the second line of \eqref{eq:11} use forward
survival for short times, splitting the convolution in the same way,
and sum \eqref{eq:9} over bins for long times. For the first line use upper distance
at the endpoint. Contributions from below the final floor obey the same
bounds. These arguments sum free means from actual sources before
intersecting with future constraints.

The probability of the first high child at the next generation without
suppression is bounded by $C e^{-A}$ times the first expression on the left
of \eqref{eq:11}, using \eqref{eq:3} and the tilted exponential tail. Add \eqref{eq:6} integrated
against the parent counts, bounded by $C e^{-A}D^{-2}$ times the second
expression. Summed to $\tau_*D^3$ this costs
$C_T e^{-A+C(1+A)\tau_*}$, small for $C\tau_*<1/2$ and large $A$.
To iterate, start the next comparison two $\lceil D^2\rceil$ blocks
before the preceding terminal time $s$, keeping the old event through
that start. The expectation of the starting integral of $1+x$ on $x\ge0$
is bounded by \eqref{eq:10} with the old constant. At all times from $s$ on,
\eqref{eq:9} controls this contribution, including after summation over bins,
and the later low sources use the same convolution with floor zero.
The new failure probability on the old event is thus at most
$C_{\rm old,T}e^{-A+C(1+A)(\tau_*+o(1))}$ with the new larger $A$.
On the overlap the old event excludes new failure. A finite induction
and then taking the largest $A$ make the overall failure arbitrarily small.

Put $M_t=\mu_t(g_{\ell_t})$. The one-step conditional expected
$\one_{E_{t+1}}M_{t+1}$ is at most
\[
 \one_{E_t}\{e^{C(1+A)/D^3}M_t+
 C[(\ell_t-\ell_{t+1})\mu_t(1)+\rho_t]\}.
\]
On the common interior use \eqref{eq:8}, the floor derivative and \eqref{eq:3}.
The newly exposed interval $[\ell_{t+1},\ell_t)$ needs a separate
bound because the clipped test jumps. It has bounded test values
and actual mass at most $Ne^{\ell_t-D}=\rho_t$ by the cap. For parents
below the old floor, the bounded expected entrance test costs
$O(\rho_t)$ as well. The expected sum of the additive terms is bounded by
\eqref{eq:11} since the changes are $O((1+t)^{-1})$ and vanish after $L^2$.
Discount and stop at first excess of a large level to bound $M_t$ by $K$
simultaneously, with arbitrarily small extra failure probability.
Before these exits $\mu_t(1)\le C_K$.

\subsection{Concentration, returns and deletion heights}\label{sub:concentration}

For the walk take $1<p\le2$ as in Theorem~\ref{thm:integer}, decreasing it if needed.
Use $p=2$ for the Brownian unit tree. In II use
$p=2$ for the bounded base. For an independent free forest over
$n\le qD^2$ with deterministic path constraints including an integer
ceiling $C_*$ at all observations, consider terminal tilted sums against
$|f|\le1$. In I the centred $p$th moment is at most
\begin{equation}\label{eq:12}
                C_q n e^{(p-1)(C_*-D)}\mu_{\rm start}(1).
\end{equation}
This includes one step without a restriction on the parent height.
Indeed for one walk family its absolute output to the power $p$ is at most
$\xi^{p-1}\sum_j |w_j|^p$, where $|w_j|\le e^{C_*-D}$ and $|w_j|$
is bounded by the child weight. Independence from $\xi$ gives
$C e^{(p-1)(C_*-D)}e^{x-D}$ in expectation. Reveal successive generations
and use the martingale of conditional terminal means. The remaining
conditional means per unit weight are at most $e^{vqD^2}$. Centre the
independent family increments, sum their $p$th moments and sum over
generations using \eqref{eq:3}. The martingale bound follows directly from
$|x+y|^p\le |x|^p+p|x|^{p-2}xy+C_p|y|^p$ with the derivative zero at
$x=0$, exposing parents successively.

For a Brownian family over any $\Delta\le1$ let $J$ be its Yule count.
Even with a restriction on entire paths,
$(\sum |w_j|)^2\le J e^{C_*-D}\sum |w_j|$. Conditional on the tree
the expected unrestricted weight of each leaf is
$e^{x-D} e^{(v-1)\Delta}$, and $\sup_{\Delta\le1}\E J^2<\infty$.
This proves the one-step bound without any independence of siblings.
The same martingale argument gives \eqref{eq:12} for integer units, allowing
additional continuous killing. We also use the one-step bound on
shorter intervals.

In II, with inner suppression, the variance bound is
\begin{equation}\label{eq:13}
       C_q n(e^{C_*-D}+D^{-M})\mu_{\rm start}(1).
\end{equation}
In the one-family estimate, the diagonal is as before. The batch cross
term is bounded by $C e^{2(x-D)}\E[k_D^2\one_{\rm kept}]$
with the expectation including the batch probability. This is at most
$C D^{-M} e^{x-D}$ by the inner cutoff and bounded mean. Use the sum of
twice the base and twice the batch square bounds. The same martingale
argument applies with position-dependent suppression. For \emph{unrestricted}
one-step outputs below $2D/3$ in II use the crude count second moment
$\le C(1+e^{D/5})$ and the clipped output bound from \eqref{eq:12}, giving an
exponentially small variance times $\mu_t(1)$.

For any adapted group of parents, also with inherited multipliers in
$[0,1]$, we may take the supremum over all intervals below the output
ceiling. For the conditional mean measure of total mass $b\le C\mu_t(1)$,
bracket cumulative intervals by quantiles at levels $j\eta$. Test \emph{both}
the open and closed cuts at each quantile, and both extremes. Each
untested cumulative interval is bracketed with gap at most $2\eta$ in
mean. A jump spanning many quantiles is tested once on each side.
This proves interval error $O(\eta)$ except with probability at most
$C(1+b/\eta)\eta^{-p}$ times the one-step moment bound. Denote the
interval supremum of a signed measure by $\|\cdot\|_{\mathcal I}$.
Convolution with a probability followed by interval restriction contracts
this norm. More generally a survival factor in $[0,1]$ at a single lower
boundary is a convex mixture of the closed and open constraints.
For fixed increments and choices of these constraints the possible
starting points for an endpoint interval form an interval. Thus accumulated
one-step errors add, up to $e^{vn}$, even for a sequence of constraints
recorded after observing the errors. Bounded variation endpoint tests
follow by integrating cumulative intervals.

We now obtain, with arbitrarily small overall limiting failure,
\begin{equation}\label{eq:14}
 \mu_t([y,y+1])\le K(1+y-\ell_t)\rho_t\quad(\ell_t\le y\le D/8),
 \qquad b_t^{\rm del}<\ell_t+B.
\end{equation}
Here $b_t^{\rm del}$ is the maximum height deleted at generation $t$
for the walk and during $(t,t+1]$ for Brownian motion, with maximum
$-\infty$ for an empty set. Increase $K$ and choose fixed $B$ as needed. A particle is initially
cold, becomes hot above $2D/3$, and becomes cold again at or below $D/3$,
with tag inherited before the update. Let $F_0(x)=f_0(x/D)$ be a smooth
cutoff in $[0,1]$, one below $D/3$ and zero above $2D/3$, and let $V_j^h$
be hot weight tested on it. Write $R_{j+1}^h$ for all actual hot-to-cold
return weight. Before the upper exits, with probability tending to one,
simultaneously
\[
           V_{j+1}^h+R_{j+1}^h\le V_j^h+C_K D^{-3}+O(e^{-cD}).
\]
Indeed the left side is at most the unrestricted free offspring test
from hot parents. The interval result with exponentially small $\eta$
applies. On $[D/4,3D/4]$ the mean change of the test is $O(D^{-2})$
by \eqref{eq:3} and centring, and the mass is $O_K(D^{-1})$ by \eqref{eq:8}.
Above $3D/4$ use the tilted tail. No hot parents lie at or below $D/3$.
Since $V_j^h=O_K(D^{-1})$, the return budget on \emph{every} interval of
$\lceil D^2\rceil$ steps is $O_K(D^{-1})$. Returns below $D/4$ have
exponentially small total weight with high probability by the gap
and \eqref{eq:3}, summed before exits.

Start at $s=\max(0,t-\lceil D^2\rceil)$. Propagate cold parents in
$[\ell_j,2D/3]$ using \eqref{eq:3} with these successive restrictions. Insert the
free mean from cold particles below the floor at every step and the actual
returns landing in the strip. Include the signed free errors of the two
cold groups. Deletions only subtract. The accumulated interval errors
are exponentially small simultaneously. The initial term costs the bound
in \eqref{eq:14} by \eqref{eq:7}, since on cold starts in the strip
$1+x-\ell_s\le Cg_{\ell_s}(x)$, or by the initial point when $s=0$.
Below-floor sources use the previous convolution. For returns above
$D/4$ with remaining length $j\ge1$, omit the forward factor in \eqref{eq:7} to
obtain
\[
 C(1+y-\ell_t)(1+j)^{-1} e^{-cD/\sqrt{1+j}}
                 \le C'(1+y-\ell_t)D^{-2}.
\]
At zero remaining length these returns do not contribute. The return
budget now proves the bin bound. The fraction above $\ell_t+B$ is at
most $C_K(1+B)e^{-B}+o(1)$ by summation, using $M_t$ above $D/8$.
For a walk, a deletion that high would leave $N$ survivors that high.
For Brownian motion use the free unit trees from $t$. The number of
leaves whose ancestral paths ever reach $\ell_t+B$ bounds the number
at that height or higher simultaneously throughout the unit. Its
conditional mean divided by $N$ tends uniformly to zero as $B$ grows.
Split at $\ell_t+B/2$, using the count bound above and the Gaussian
maximum bound below. Its conditional variance is $O(N)$ by the second
moment of the Yule count. Take the mean below $N/2$ and sum Chebyshev
bounds over the units. This proves \eqref{eq:14}. Write $U_t^+$ for the event that $E_t$ and the bounds on $M_j$,
bins and deletions hold through $t$, with no shortage. For Brownian
motion this tests $b_j^{\rm del}$ only for $j<t$. Thus $U_t^+$ is
$\cF_t$-measurable. Given any $\epsilon>0$ we can choose $A,K,B$
so that $\Pr((U_t^+)^c)\le\epsilon+o(1)$ throughout the horizon.

\section{Preparation}\label{sec:prep}

Write $g=g_0$, $Z_n^i=\mu_n^i(g)$ for an inherited colour $i$,
$Z_n=\mu_n(g)$ and $p_n^i=Z_n^i/Z_n$ with any probability-vector fallback.
Fix $M>500/(p-1)$ and use it throughout, also in the inner ceiling
$C_*=D-M\log D$. At a fixed time $s_0$ at least $cN$ particles lie
above $\ell_0+B+3$ with probability tending to one. For a walk a positive
increment greater than a fixed $h>0$ in critical coordinates has
positive probability by centring and nondegeneracy under the tilt.
Use just the first ordinary child when present and a fixed sequence
of floors increasing by $h$, applying binomial concentration at each
of finitely many steps. In II the success probability has a uniform
positive lower bound. We may confine these roots to a fixed bounded
interval above the floor. For the fixed walk use the free forest law of large numbers
at fixed time. For II the expected number above a high fixed offset is
arbitrarily small relative to $N$ by \eqref{eq:3}, and the free count variance
divided by $N^2$ is $O_{s_0}((1+e^{D/5})/N)$ by the ordinary branching
second moment recursion.

For Brownian motion the population dominates $N$ independent unsplit
motions in position order. Match the motions to distinct particles.
At a split continue the tracked motion, if any, with one child.
If a tracked particle is removed, reassign its motion to the unused
survivor, which is at least as high. Future increments remain independent
by the strong Markov property. Thus $s_0=1$ suffices by a Gaussian tail
bound and concentration. The free forest law of large numbers at time
one again permits a bounded upper offset. Reassignment is used only
for this comparison of counts. All subsequent colours use actual parents.

From these roots run inner paths in $[\ell_0+B+1,C_*]$ to $n_0$.
In Brownian motion keep the paths in this strip continuously.
Every such path is actually retained on $U_{n_0}^+$, since it stays
above every deletion. Their initial mass is bounded above and below
by positive constants. The entrance bound gives expected terminal
mass at least $c'/D$ on $[D/3,2D/3]$ conditional on the roots. By
\eqref{eq:12}, \eqref{eq:13} it exceeds half this amount with high probability. Thus
$Z_{n_0}\ge z_0>0$ except on upper failure or an event of probability
$o(1)$. All free-tree estimates precede intersection with the future
upper bounds.

\section{The critical wave without a Fourier gap}\label{sec:wave}

Use the fixed law of I or the fixed \emph{ordinary} law of II, with its own
critical coordinates $V_0$ and tilted step $W_0$. Subscript zero in this
section refers to this fixed law. Let $Y$ be the limit of the derivative
martingale of its reflected free branching random walk, in the normalization
$\lim_{n\to\infty}\sum_{|j|=n} S_j e^{-S_j}$, where $S_j$ sums the steps
$-V_0$ on a lineage. By Buraczewski, Iksanov and Mallein \cite[Section~1 and Theorem~2.1]{BIM}, $Y$ is nonnegative,
positive with positive probability, and
$\E[Y\one_{\{Y\le u\}}]\sim\log u$. This first-order result
uses Condition S, including in the arithmetic case. Indeed the boundary
identities and variance are exactly the tilt identities, $\sum_j e^{V_{0,j}}$
has a $1+\epsilon$ moment by the count moment and the local exponential
moment, and $\sum_j(-V_{0,j})_+e^{V_{0,j}}$ is bounded by a constant times the
ordinary count. In fact, for the walk and $J$ ordinary children,
convexity gives
\[
 \E\Big(\sum_{j\le J}e^{V_{0,j}}\Big)^{1+\epsilon}
 \le \E J^{1+\epsilon}\,\E e^{(1+\epsilon)V_0},
 \qquad \sum_{j\le J}(-V_{0,j})_+e^{V_{0,j}}\le J/e.
\]
For Brownian motion condition on the Yule tree and use its finite
count moments and the Gaussian marginal of each leaf. Thus both
logarithmic requirements hold. In II only this fixed ordinary tree
is used to construct the wave. The additive
martingale vanishes and the branching property gives
$Y\stackrel d=\sum_j e^{V_{0,j}}Y_j$ for independent copies. Extinction
may give $Y=0$.

Put
\[
 h(s)=1-\E e^{-e^{-s}Y},\quad F(s)=e^s h(s),\quad
 b(s)=\E F(s-W_0)-F(s).
\]
Then $h(s)=1-\E\prod_j(1-h(s-V_{0,j}))$ and $F(s)\sim s$ at
$+\infty$. To see the latter, write $H(u)=\E[Y\one_{Y\le u}]$.
Then $u\Pr(Y>u)\le\sum_{j\ge0}2^{-j}(H(2^{j+1}u)-H(2^ju))=o(\log u)$
by dominated convergence after division by $\log u$. On $Y\le\epsilon e^s$
the scaled deficit is $Y(1+O(\epsilon))$, and the rest contributes $o(s)$
for fixed $\epsilon$.

The function $b$ and each of its derivatives decay exponentially
at both ends. Differentiation under the Laplace integral is justified
by $z^k e^{-z}\le C_k(1-e^{-z})$ for $k\ge1$ and $z\ge0$. At $-\infty$ use $|h^{(j)}|\le C_j h$ and $\E e^{-W_0}$
finite. For a walk, at $+\infty$ put $t(s)=\E h(s-V_0)$ and let $J$ be the
ordinary family size. Then
\[
 b(s)=e^s R(t(s)),\qquad R(t)=\E[Jt-1+(1-t)^J].
\]
For $0<t\le1/2$, $|R^{(j)}(t)|\le C_j\E J^p\,t^{p-j}$.
For $j=0,1$ split at $Jt=1$ and use the quadratic or linear small-argument
bound respectively. For $j\ge2$ use the falling factorial times
$(1-t)^{J-j}$, bounded by $C_j J^p t^{p-j}$. Since
$|t^{(j)}|\le C_jt$ and $t\le C_\gamma e^{-\gamma s}$ for any
$1/p<\gamma<1$, the assertion follows. In particular this estimate needs
no untruncated second moment of the count.

For the Brownian unit tree let $J$ be the number of leaves and
write $h_j=h(s-V_{0,j})$. In this case
$b(s)$ is $e^s$ times the expectation of
\[
  \sum_j h_j-\Big(1-\prod_j(1-h_j)\Big)
       =\sum_{i<j}h_i h_j\prod_{k<i}(1-h_k).
\]
Its $r$th derivative inside the expectation is bounded by
$C_r(1+J^r)\sum_{i<j}h_i h_j$ using $|h^{(k)}|\le C_k h$.
For $1/2<\gamma<1$ bound $h_j$ by
$C_\gamma e^{-\gamma s+\gamma V_{0,j}}$.
Conditional on the tree, joint Gaussian exponential moments of any
two leaves are uniformly bounded because their covariance is at most
two. This gives exponential decay after multiplication by $e^s$.
The same pair estimate, without derivatives, controls the nonlinear
error for any deficits in $[0,1]$ with this exponential bound.

\subsection{The frequency calculation}\label{sub:fourier}

Write
\[
 B(z)=\int_{\R} e^{-zs}b(s)\,ds,\qquad
 M(z)=\E e^{-z W_0}-1,\qquad
 \mathcal R=\{\omega\in\R:\E e^{-i\omega W_0}=1\}.
\]
Then $M(z)=az^2/2+\mathfrak m_3 z^3+O(z^4)$ at zero, and
$\widehat F(z)=B(z)/M(z)$ on a small positive line wherever the
denominator is nonzero. Here the transform convention is $e^{-zs}$.
At every $i\omega$ with $\omega\in\mathcal R$ the expansion of $M$
is identical in $z-i\omega$, since $e^{-i\omega W_0}=1$ almost surely.
Define
\begin{equation}\label{eq:15}
 c_0=\frac{2B'(0)}{a}-\frac{4\mathfrak m_3 B(0)}{a^2},\qquad
 c_\omega=\frac{2 B'(i\omega)}{a}\quad(0\ne\omega\in\mathcal R).
\end{equation}

Take an even nonnegative Schwartz probability density $\zeta$ with smooth
compactly supported Fourier transform as in Section~\ref{sub:interval}. Set
$\zeta_K(s)=K\zeta(Ks)$, $F_K=F*\zeta_K$, and temporarily use $K$ here
only as a frequency cutoff. For fixed $K$, as $s\to+\infty$,
\begin{equation}\label{eq:16}
 F_K(s)=s+c_0+
     \sum_{\omega\in\mathcal R\setminus\{0\}}
       \widehat\zeta(\omega/K)c_\omega e^{i\omega s}
     +O_{K,m'}((1+s)^{-m'})
\end{equation}
for every $m'$, also after any fixed number of differentiations of the
expansion. The transform of $\zeta$ in this formula uses $e^{-i\omega s}$.
Only finitely many terms occur.

For proof, take the distributional boundary value of
$\widehat F(\epsilon+i\xi)$ as $\epsilon\downarrow0$ on a compact interval
containing the cutoff support in its interior. This is legitimate since
$F$ has linear growth to the right and exponential decay to the left.
The only possible singularities there lie at the isolated double
zeros of $M$. Indeed the resonance set is a closed additive subgroup
and is discrete by the nonzero quadratic coefficient. On the compact
frequency range analyticity leaves a strip free of other zeros. Subtract the principal parts at these points before
taking the limit. The remainder times the cutoff is smooth and compactly
supported. A principal part $A_\omega/(z-i\omega)^2+C_\omega/(z-i\omega)$
inverts to $\one_{s>0} e^{i\omega s}(A_\omega s+C_\omega)$ before
convolution. This follows by direct transformation with the positive
damping $\epsilon$. Convolution at large positive $s$ replaces the
half-line by the whole line up to Schwartz error. Thus the coefficient
of $s$ is a finite trigonometric polynomial with terms
$\widehat\zeta(\omega/K)2B(i\omega)/a$. Since $F_K(s)/s\to1$, taking
mean Fourier coefficients gives $2B(0)/a=1$ and $B(i\omega)=0$ for
every nonzero resonance by increasing $K$. Evenness preserves the
constant at zero. The remaining simple residues give \eqref{eq:15}, \eqref{eq:16}.
This argument never divides by a characteristic function difference
at unbounded frequencies with no lower bound.

If $\mathcal R\ne\{0\}$ then $W_0$ is supported on $h_0\mathbb Z$ with
maximal origin span $h_0$, and $\mathcal R=(2\pi/h_0)\mathbb Z$.
In this case there is the stronger \emph{exact asymptotic correction}
\begin{equation}\label{eq:17}
 F(s)=s+c_0+C_{\rm per}(s)+O(e^{-c s}),\qquad
 C_{\rm per}(s)=\sum_{j\ne0} c_{2\pi j/h_0} e^{2\pi i j s/h_0}.
\end{equation}
Indeed $M$ is periodic in the imaginary direction and a sufficiently
thin closed strip only has the stated zeros, by compactness in one period.
$B$ and $B'$ decay faster than every power of imaginary frequency on
this strip by the derivative bounds above. Invert on a positive line
and move to a negative line along rectangles ending at half periods.
Horizontal integrals vanish and the new line contributes $O(e^{-cs})$.
The residue series and its derivatives converge absolutely. The
correction has zero mean. If the maximal affine support is $b+h\mathbb Z$
with $b/h=r/q$ in lowest terms, the origin span is $h/q$, by the
subgroup generated by differences and the offset. If $b/h$ is irrational,
there is no nonzero resonance. The affine support here is for the
\emph{centred critical displacement}, with the same null sets as its tilt.

\subsection{Matching without a pointwise rate}\label{sub:matching}

For the rest of the proof use $P$ for the frequency cutoff instead of $K$.
Take a compact positive interval of Laplace parameters $\lambda$, put
$l=\log\lambda$, $d=D-x$, and choose $d_*>1$ sufficiently large for this
interval. Use the scaled top shape
\begin{equation}\label{eq:18}
 T_{P,l}(d)=
 \begin{cases}
 F(d-l),&d\le d_*,\\
 F_P(d-l),&d>d_* .
 \end{cases}
\end{equation}
For $P\ge1$ it is bounded by $C(1+d_+)$ uniformly. Its deficit
$\lambda e^{-d}T_{P,l}(d)$ lies in $[0,1]$, since for large $d$ the
linear bound suffices and for small $d$ it is $h(d-l)$. It is increasing
in $\lambda$ because $F-F'>0$ and the convolution is positive.
Derivatives in $l$ have the same linear bounds. The seam is fixed in $d$, so differentiating with respect to $l$
never moves it.

We give a precise error assertion for this replacement. With $d$ as the
parent coordinate, apply one free ordinary generation in fixed critical
coordinates at zero drift to the deficits of \eqref{eq:18} at $d-V_{0,j}$.
Subtract the parent deficit and scale by $e^d/\lambda$. Call the result
$E_{P,l}(d)$. For each fixed $A$,
\begin{equation}\label{eq:19}
 \lim_{P\to\infty}\sum_{j\ge-\lceil A\rceil}
 (1+|j|)\sup_{j\le d\le j+1,\,l}|E_{P,l}(d)|=0 .
\end{equation}
On compact sets the fixed wave identity and local uniform convergence
$F_P\to F$ give the claim by the product Lipschitz inequality and the
tilted integrable linear bound. At large $d$ the nonlinear error relative
to the linear mean is $O(e^{-(p\gamma-1)d})$ by the bound for $R(t)$, or the Brownian pair estimate, since
all deficits are bounded by $C_\gamma e^{-\gamma d}$. The linear
difference for the globally convolved shape is $(b*\zeta_P)(d-l)$,
bounded by $C_j(1+d)^{-j}$ for every fixed $j$ uniformly in $P\ge1$.
Returning to $F$ on $d\le d_*$ incurs an exponentially small tilted
tail at a distant parent. These summable bounds prove \eqref{eq:19}. In
particular the cutoff can be chosen after estimating the integrated
error. An unquantified $o(1)$ at a moving matching height, multiplied
by the increasing mass of the matching region, would leave an uncontrolled
error.

\section{Product test and the clock}\label{sec:product}

Let $R>B+2$ be a fixed lower zero, $J_D=\log D$. For $x\le R$ put
$H_\lambda(x)=0$. For $d\le J_D$ put
$H_\lambda(x)=\lambda e^{-d}T_{P,l}(d)$. Between these pieces put
$H_\lambda(x)=\lambda e^{-d} f_l^*(x)$, specified below.
Write $f_l(x)=e^{D-x}H_\lambda(x)/\lambda$ on the whole line.
In either experiment let
\[
 G_\lambda(x)=1-\E\prod_j(1-H_\lambda(x+V_j+v))
\]
be the one-parent union deficit for a \emph{free} generation.
The product uses all descendants of a unit tree in the Brownian case.
In particular we impose neither of the auxiliary suppressions when
computing $G_\lambda$.

\subsection{Fixed law and propagation of the periodic modes}\label{sub:modes}

In I use $k_l=\pi/(D-R+c_0-l)$, $r_l$ given by the equation in Section~\ref{sub:long} with this $k_l$, and
\begin{equation}\label{eq:20}
 \begin{aligned}
 f_l^*(x)={}&e^{r_l(x-D)}\frac{\sin(k_l(x-R))}{k_l}\\
 &+\sum_{0\ne\omega\in\mathcal R}
 \widehat\zeta(\omega/P)c_\omega e^{i\omega(D-x-l)}
 \frac{\sin(\sigma_\omega(x-R)/D)}{\sin\sigma_\omega},
 \qquad \sigma_\omega=\pi\sqrt{1-i\omega}.
 \end{aligned}
\end{equation}
The conjugate terms pair to a real function. The denominators in the sum
do not vanish since $\sigma_\omega$ is nonreal. At the lower zero these
modes vanish and within $3J_D$ of the upper edge their envelopes equal
$1+O_{[P]}((1+J_D)/D)$. The subscript $[P]$ on a deterministic
bound indicates dependence on the Fourier cutoff.

For a resonant mode times an envelope $A_\omega(z)$, $z=(x-R)/D$,
the scaled linear residual after factoring out the mode is
\[
 \frac{1}{D^2}\left[ (1-i\omega)\Lambda A_\omega(z)
               +\frac{a}{2} A_\omega''(z)\right]+O_{[P]}(D^{-3}).
\]
Indeed $e^{-i\omega W}=1$ exactly, and the shift by $v$ gives the
complex factor $e^{(1-i\omega)v}$. Taylor expansion is uniform on
$R\le x\le D$, since the finite set of envelopes grows at most
exponentially in the scaled distance. The bracket vanishes by \eqref{eq:20}.
This is the periodicity correction in the moving strip. Omitting the
phase drift $-i\omega v$ would produce a resonant boundary problem.
The ordinary sine in \eqref{eq:20} has eigenvalue
\begin{equation}\label{eq:21}
            1-\pi^2 a(R-c_0+l)D^{-3}+O(D^{-4}).
\end{equation}
For an affine walk every actual generation has phase $3\log L+n(b+v)$ modulo the affine
span $h$, so the compatible-point prescription of Section~\ref{sub:interval} also
applies at random deletion heights.

\subsection{The scale-dependent law}\label{sub:vary}

In II there are no nonzero resonances. For $A_0(z)=1-(1-e^{-z})/z$
define
\[
\begin{aligned}
 c_{\rm sat}&=\int_{\R}\big[A_0(e^r)-\one_{\{r>0\}}\big]\,dr,\\
 \mathcal V_l(y)&=w(y)\left(c_{\rm sat}+l+\log\frac{\phi(y)}{m_0}\right).
\end{aligned}
\]
Set $\mathcal V_l=0$ off the support of $w$. The integral and its first absolute
moment are finite by the two exponential tails in $r$. In fact
$c_{\rm sat}=\gamma_{\rm E}-1$, where $\gamma_{\rm E}$ is Euler's
constant. Write $A_0(z)=\int_0^1(1-e^{-tz})\,dt$. For a unit
exponential variable $E$, the integrand at $z=e^r$ is
$\Pr(\log E-\log t\le r)$. Integration of the difference from the
step at zero gives $-\E\log E+\log t$. Integrating in $t$
over $(0,1)$ gives the stated constant. Absolute integrability follows from that of
$|\log E|+|\log t|$. Let
$\psi_l,\lambda_l^*$ solve \eqref{eq:2} with potential $U+D^{-1} \mathcal V_l$ on
$[R/D,1+(c_0-l)/D]$, with the same upper derivative normalization.
Extend by the ODE and take
\[
 f_l^*(x)=D e^{-v(x-D)/a_D}\psi_l(x/D).
\]
Dependence on $l$ in the bulk scaled eigenfunction is $O(D^{-1})$
in each fixed smooth norm on compact sets, by the shooting argument.
Differentiation of the boundary equations and integration against the
unperturbed eigenfunction gives
\begin{equation}\label{eq:22}
 \lambda_l^*=\Lambda_D+
 \frac{1}{D I}\left\{\frac{a}{2}\left[\phi'(0)^2 R-c_0+l\right]
                       +\int_0^1 \mathcal V_l\phi^2\right\}+O(D^{-2}).
\end{equation}
Indeed an endpoint moving by $h$ gives boundary variation $-h\phi'$
there. The boundary term in the differentiated equation is the left
slope squared times the left change minus the right slope squared times
the right change, with factor $a/2$. The potential derivative contributes
its integral against $\phi^2$. Replacing $a_D$ by $a$ in the first
variation costs $O(D^{-2})$ in its coefficient.

To justify this potential we compute the full nonlinear residual. Put
$t=\E H_\lambda(x+V+v)=\lambda e^{-d}\mathcal K f_l(x)/m_D$.
Let $B_0=1-\E(1-t)^{\xi_0}$ and integrate $1-(1-t)^{k_D(u)}$
against the batch probability in \eqref{eq:1} to get $B_1$.
Independence of the two count mechanisms gives the exact identity
\[
 G_\lambda=B_0+B_1-B_0B_1
     =m_Dt(1-\Delta_D(t))-(m_0t-B_0)-B_0B_1 ,
\]
where $\Delta_D$ is defined below.
For $d>2J_D$, the ordinary nonlinear error and the product of the
ordinary and batch deficits after scaling are $O(e^{-c d})$, since
the two deficits are at most their means and the base has bounded
count. The remaining scaled linear term including batch saturation is
\begin{equation}\label{eq:23}
 (1-\Delta_D(t))\mathcal K f_l(x),\quad
 \Delta_D(t)=D^{-2}\int w(u)
 \left[1-\frac{1-(1-t)^{k_D(u)}}{k_D(u)t}\right]du .
\end{equation}
At zero use continuous extension. We claim uniformly on $R\le x<D-2J_D$
\begin{equation}\label{eq:24}
            \Delta_D(t)=D^{-2} U(x/D)+D^{-3}\mathcal V_l(x/D)+O(D^{-4}).
\end{equation}
On a fixed slightly enlarged compact neighbourhood of $[4/5,9/10]$
inside $(0,1)$, put $y=x/D$. There
$\lambda\mathcal K f_l(x)/(m_D D)=\lambda\phi(y)/m_0+O(D^{-1})$
uniformly and it is bounded away from zero. The quotient in \eqref{eq:23} can
use $e^{-kt}$ in place of $(1-t)^k$ with error $O(t)$ by the logarithm
expansion, and $k$ can be unrounded at exponentially small cost since
$z A_0'(z)$ is bounded. Both errors are exponentially small here.
For $b$ in a compact positive interval,
\[
 \int w(u)A_0(be^{D(y-u)})\,du
   =U(y)+D^{-1} w(y)(c_{\rm sat}+\log b)+O(D^{-2}).
\]
Subtract the step function, substitute $r=D(y-u)$,
and use the first absolute moment of the difference kernel. Translating
$r$ by $\log b$ gives the indicated sign. This proves \eqref{eq:24} there.
Below the enlarged neighbourhood $kt$ is exponentially small by the
linear bound $|\mathcal K f_l|\le CD$. Above it $kt$ is exponentially
large since $\mathcal K f_l$ is bounded below by a positive constant
there for $d>2J_D$ by the simple upper zero and a bounded increment
event. The inequalities for the bracket in \eqref{eq:23}, at most $kt/2$ for
small $kt$ and within $1/(kt)$ of one for large $kt$, finish the proof.

For both experiments write
\begin{equation}\label{eq:25}
 b_l=b_R+\alpha_U l,\qquad
 b_R=\frac{a}{2I}[\phi'(0)^2R-c_0]+I^{-1}\int_0^1 \mathcal V_0(y)\phi(y)^2\,dy,
\end{equation}
where $\mathcal V_0$ is the potential perturbation at $l=0$ in II
and zero in I. By \eqref{eq:4} this agrees with \eqref{eq:21}, \eqref{eq:22}. The full-line
linear mean of $f_l^*$ minus $f_l^*$ in I, or the mean multiplied
by $1-\Delta_D(t)$ minus $f_l^*$ in II, equals
$-D^{-3}b_l f_l^*+O_{[P]}(D^{-3})$ in the indicated interior.
In I the residual of the extra modes is $O_{[P]}(D^{-3})$ and their size is
bounded. In II the Gaussian expansion of Section~\ref{sub:long} gives
$D^{-2}(\Lambda_D-\lambda_l^*) f_l^*+O(D^{-3})$ by \eqref{eq:24}. The
$O_{[P]}(D^{-3})$ here is an \emph{absolute} error against the unnormalized
tilted mass, whose expected total is $O(D^{-1})$.

\subsection{The integrated one-step error}\label{sub:residual}

We now integrate the residual against the actual population.
The top seam is treated using \eqref{eq:19}, whereas clipping at the lower
zero leaves a term of order one per unit of local mass.
The shapes in both experiments give valid monotone deficits for all
sufficiently large $D$ at fixed $P,R$ and fixed compact parameter range.
In the middle, the main shape is comparable to $\min(x-R,d)$.
The bounded corrections and their $l$ derivatives in \eqref{eq:20} are
$O_{[P]}(\min(1,(x-R)/D))$. The main shape has $l$ derivative
$O(\min(1,(x-R)/D))$, by smooth dependence or the sine formula,
using its common lower zero. Thus $f_l^*>0$ there and
$\partial_l(\lambda f_l^*)>0$ because $d\ge J_D\to\infty$.
The deficit is bounded by $C(1+d)e^{-d}$ in that middle piece and
by one everywhere. The top bounds follow from \eqref{eq:18}. For the lower-exit
test below one can use $f_l\le Cg$ throughout $[0,H]$, independent of
$P$ for sufficiently large $D$ after $P$ is fixed. On the top use
the uniform linear bound, and in the middle absorb the bounded modes
into the main shape using $J_D\to\infty$.

Set
\[
 q_R(x)=\E(x+W_0-R)_+-(x-R)_+,\qquad \sigma_0=\phi'(0).
\]
This nonnegative Lipschitz function has exponentially decreasing tails
about $R$ by centring. Uniformly in deterministic $n\ge n_0$ through the
fixed horizon,
\begin{equation}\label{eq:26}
 \lim_{P\to\infty}\limsup_{N\to\infty}
 D^3\,\E\left[\one_{U_n^+}\int
 \sup_l\left|\frac{e^d}{\lambda}(G_\lambda-H_\lambda)
           +D^{-3}b_l g-\sigma_0 q_R\right|\,d\mu_n\right]=0.
\end{equation}

Here is the matching argument in detail. For $J_D\le d\le3J_D$ the
middle formula differs from $F_P(d-l)$ by at most
\[
 C_P\big((1+J_D)^3/D^2+(1+J_D)/D+(1+J_D)^{-6}\big).
\]
Use \eqref{eq:16}, the slope $-1$ at the upper zero, the vanishing second
derivative there, and the envelopes in \eqref{eq:20}. At $d\le2J_D$ replace the
test by \eqref{eq:18}, for parents and children. The product Lipschitz bound is
the sum of individual absolute differences, so after scaling it uses
\eqref{eq:3}. Children with $d_{\rm child}>3J_D$ cost $C_P(1+J_D)e^{-cJ_D}$
by the tilted tail, and the others cost the displayed matching bound.
The same estimates hold for negative $d\ge-A$. Multiplication by
$O_A((1+J_D)^2)$ tends to zero, as required by \eqref{eq:10}.

For the resulting top test with drift, the linear convolution on the
globally smoothed part changes by $O_{[P]}(v(1+d_+))$ in I. In II the
Gaussian laws for the ordinary critical and actual displacements differ
in their parameters by $O(D^{-2})$. For a scaled test bounded by
$C(1+d_+)$, integrating the absolute difference of the two exponentially
weighted Gaussian densities with weight $1+|z|$ costs $O(D^{-2})$,
by differentiating the Gaussian density. This gives
$O(D^{-2}(1+d_+))$ also after the product Lipschitz bound. Additional
batches cost at most the same bound by their mean fraction $D^{-2}$.
For I, a seam in \eqref{eq:18} can be crossed by the drift even at an atom.
On each fixed compact parent range compare directly with the continuous
unsmoothed wave, using uniform convergence there and the tilted tail.
For large $d$ the linear error of changing back from $F_P$ below $d_*$
is bounded by $C e^{-c(d-d_*)}$, as in \eqref{eq:19}, also after the drift shift.
The nonlinear error has the same exponential bound as in \eqref{eq:19}.
Thus truncating first to fixed compact $d$, and using \eqref{eq:19} and its
summable tail bounds, leaves zero in the iterated limit. The extra
$O_{[P]}(D^{-2}(1+d_+))$ costs $O_{[P]}(D^{-2}(1+J_D)^3)$ after summing
weighted bins. The analytical comparison terms in \eqref{eq:26} are negligible
on this top range by \eqref{eq:10}.

For $d>2J_D$ in I the nonlinear error after scaling is $O(e^{-cd})$
by the estimate for $R(t)$ or the Brownian pair bound in Section~\ref{sec:wave}. In II use \eqref{eq:23}, \eqref{eq:24}.
The upper replacement of the full-line shape costs
$C_P(1+d)e^{-cd}$ under \eqref{eq:3} on $R\le x<D-2J_D$, since the gap is at
least $d/2$ and the extensions grow at most linearly times a small
exponential in the distance from the upper zero. These errors are
$o(D^{-3})$ in integrated expectation by \eqref{eq:10}. Replacing $f_l^*$ by
$g$ in the eigenvalue term costs $O_{[P]}(D^{-4})$ there by \eqref{eq:11} and the
bounded difference, using smooth dependence for II.

The lower replacement on $x\ge R$ is the image of $-f_l^*\one_{x\le R}$
under the linear kernel with its multiplier. It is bounded by
$C_P e^{-c|x-R|}$ and tends uniformly on compact sets to
$\sigma_0\E(R-x-W_0)_+=\sigma_0 q_R(x)$. Indeed the shape approaches
the line of slope $\sigma_0$ at $R$, including across that zero, and the
multiplier tends to one. For $x<R$ use the clipped test directly.
The scaled union is at most $C_P e^{-c|x-R|}$ by the tilted tail and
the bound by $C_P(1+y-R)$ on scaled shapes at $y>R$. On compact sets
it tends to $\sigma_0\E(x+W_0-R)_+$ by the same linear limit,
the ordinary nonlinear bound and, in II, the vanishing batch mean
fraction. These arguments do not evaluate an extended eigenfunction
at an arbitrarily negative parent. Sum using \eqref{eq:10} and
$\mu_n((-\infty,0))\le L^{-3}$. This proves \eqref{eq:26}.

\section{Products and a lower bound}\label{sec:lower}

\subsection{The free product expansion}
Use a finite palette of inherited colours. Let $\mathcal F_n$ be the
observed history through $n$, including marks revealed by then and,
in II, the batch parameters of the actual reproduction steps so far.
Define
\[
 \mathcal P_n(\lambda)=\prod_j(1-H_{\lambda_{c(j)}}(x_j)),\qquad
 S_n=\sum_i\lambda_i Z_n^i .
\]
For a free next generation denote the product by $\mathcal P'$. For $n\ge n_0$ on the
upper event we have
\begin{equation}\label{eq:27}
 \begin{aligned}
 \E_n\mathcal P'-\mathcal P_n
 &=e^{-S_n}\sum_i\lambda_i\big[
 D^{-3} Z_n^i(b_R+\alpha_U\log\lambda_i)
 -\sigma_0\mu_n^i(q_R)\big]+e_n,\\
 \mathcal P_n&=e^{-S_n}+o_{L^1}(1),\\
 \partial_{\lambda_i}\mathcal P_n&=-Z_n^i e^{-S_n}+o_{L^1}(1).
 \end{aligned}
\end{equation}
The error in the first line satisfies
$\lim_{P\to\infty}\limsup_N D^3\sup_n
\E[\one_{U_n^+}|e_n|]=0$, uniformly in current adapted
colourings and compact parameters. The last two lines use the same
indicators for fixed $P$.

Indeed $D^3\mu_n(q_R)\le C_K(1+R)$ by \eqref{eq:14}, the cap below zero and
exponential decay above $D/8$. The sum of the absolute changes
$|G_{\lambda_{c(j)}}(x_j)-H_{\lambda_{c(j)}}(x_j)|$
of the individual conditional mean deficits is bounded by $C D^{-3}$ plus a remainder controlled
by \eqref{eq:26}. The maximum deficit goes to zero in probability by \eqref{eq:10} at
bounded upper distances, and the uniform bound further down.
The sum of deficits differs from $S_n$ by $o_{L^1}(1)$ by the bounded
shape difference in the middle, \eqref{eq:11}, and \eqref{eq:10} on $d\le J_D$ where
the scaled difference is $O(1+J_D)$. The same comparisons hold for
parameter derivatives by the derivative estimates in Section~\ref{sub:residual}.
The sums of absolute derivatives are bounded by $C_P(1+Z_n)$.
Thus all cofactors in a telescoping change of the product to its free
mean can be replaced by $e^{-S_n}$ with an error tending to zero in
probability uniformly over the omitted factor. Multiply the bounded
$D^{-3}$ part by this error and use boundedness of cofactors for the
remainder. This yields \eqref{eq:27} including the derivative assertion.
For smooth parameters on time $n/D^3$ the additional first-line term
is $-D^{-3}e^{-S_n}\sum_i\dot\lambda_i Z_n^i$, by integrating the
derivative over the parameter increment.

\subsection{Selection and stopping}
For a walk, removal below $B$ changes no factor since $R>B+2$.
Here $\ell_t=0$ after preparation. In sums through a stopping time include the entering step from a good
state, using the unconditional free generation given the present state.
Charge a discrepancy at the first high deletion only once, by the
bound on the functional used.

In Brownian motion continue each deleted line by an independent free
tree. Its descendants may cross $R$ before the end of the unit.
The expected absolute product error attributable to deletions at
$x\le B$ in one unit, given the starting state, is at most
\begin{equation*}\tag{D}\label{eq:deletions}
 C\lambda_+ e^B L^{-3}\exp[-c(R-B)^2],
 \qquad \lambda_+=\max_i\lambda_i .
\end{equation*}
Indeed $H_\lambda(y)\le C\lambda_+(1+y-R)e^{y-D}$ for $y>R$.
The constant may be taken independent of the compact parameter range
for sufficiently large $D$ after the range, $P$ and $R$ are fixed.
For the middle piece use the bounded slope at the lower zero. In
the top piece $d\le\log D$, so the linear bound on the scaled shape
is absorbed by $1+y-R$.
Apply $\mathcal K_\Delta$ for the remaining fraction of the unit and
use the Gaussian tail. The removed subtrees are disjoint and the
conditional expected number of removals in a full unit is $N$.
Summing proves \eqref{eq:deletions}, also for predictably included
steps. A first higher deletion can still be charged by the uniform
bound on the functional.

\subsection{A positive reproductive mass}

To obtain a positive lower bound use just one colour from $n_0$ and
solve
\[
       \frac{d}{du}\log\lambda=b_R+\alpha_U\log\lambda,\qquad
                          u=(n-n_0)/D^3.
\]
For the walk choose $R>B+2$ fixed.
For Brownian motion the solution is
$\log\lambda(u)=(\log\lambda_0+R-c_0)e^{\alpha u}-(R-c_0)$. The trajectory from a large fixed $\lambda_0$
lies in a compact positive interval on the fixed horizon. The bulk
term of \eqref{eq:27} cancels and the remaining term is nonpositive. Start on
$U_{n_0}^+$ and $Z_{n_0}\ge z_0$, stop at upper failure, $Z_n<m_*$,
or the horizon. The expected stopped product times the initial event
indicator is at most $e^{-\lambda_0z_0}+\Pr(\text{upper failure})$
plus a term vanishing as $N\to\infty$ then $P\to\infty$, and in
Brownian motion the additional error
$C_T\lambda_+e^B e^{-c(R-B)^2}$ from \eqref{eq:deletions}, with
$\lambda_+$ now the maximum along the trajectory.
At a lower exit with no upper failure the product is at least
$1-C m_*$ by $f_l\le Cg$ on $[0,H]$, uniformly for large $D$ at fixed
$P$. Choose the initial failure small, then $\lambda_0$ large, then in Brownian motion $R$ large, and
finally $m_*$ small. Indeed $\log\lambda_+=O_T(R+|\log\lambda_0|+1)$,
so the Gaussian error tends to zero. The choice of $R$ in this
argument does not constrain the lower zero used later. This proves that the upper conditions together with
$Z_n\ge m_*$ from $n_0$ can be imposed with arbitrarily small limiting
failure. Denote their holding through $t$ by $G_t$. They involve no
Fourier cutoff or test colour.

\section{Colours at the selection threshold}\label{sec:mix}

At any deterministic $r\ge n_0$ assign an arbitrary finite colouring
measurable at that time, with independent auxiliary randomness allowed.
Throughout a comparison from $r$ to $t$ each child inherits its
parent's colour without reassignment. The size of the palette is fixed. All convergence statements
on $G_t$ refer to intersections with this event. They hold along
every sequence of deterministic times and initial assignments in the
indicated ranges.

\subsection{Interior relaxation}\label{sub:relax}

For $t-s\sim qD^2$, $q>0$ fixed and $r\le s$,
$Z_t^i-Z_s^i=o_{\Pr}(1)$ on $G_t$. If $(t-r)/D^2\to\infty$ then
for each continuous $f$ compactly supported in $(0,1)$,
\begin{equation}\label{eq:28}
 D\mu_t^i(f(x/D))-
       \frac{Z_t^i}{I}\int_0^1\phi(y)f(y)\,dy=o_{\Pr}(1)
                      \quad\text{on }G_t .
\end{equation}
To see this put $\mathcal H=-a\partial_y^2/2+U$ with Dirichlet
conditions on $(0,1)$ and extend its heat output by zero. Then
\begin{equation}\label{eq:29}
 D\mu_t^i(f(x/D))=
 D\mu_s^i\big((e^{q(\Lambda-\mathcal H)} f)(x/D)\big)+o_{\Pr}(1)
                       \quad\text{on }G_t.
\end{equation}
For a nonnegative test use nested free paths with the actual root
labels, inside $[B+1,D-M\log D]$ with inner suppression, and inside
$[-J_0,H]$ with upper suppression, for fixed $J_0>1$. In the inner
case impose continuous confinement for Brownian motion, so all
inner paths survive on $G_t$. The outer restriction is at integer times. In the outer case add back paths
entering below $-J_0$ at an integer. Each observation below that level
has mass at most $e^{-J_0}L^{-3}$, so summing unrestricted free means
from those particles costs $O_q(e^{-J_0})$ after scaling. The inner
sum concentrates by \eqref{eq:12}, \eqref{eq:13}. The two free means have the same limit
for compact interior starts, uniformly by the invariance principle
along convergent sequences of starts. The deterministic drift divided
by $D$ disappears, while \eqref{eq:5} and its inner version yield the path
weight $\exp(-\int_0^q U(Y_v)\,dv)$ for Brownian motion $Y$ of
variance rate $a$. This is the Dirichlet Feynman--Kac formula. The
boundary event is a continuity set by immediate Brownian crossing.
By \eqref{eq:10} and the cap, $\E[\one_{G_s}D\mu_s(1)]$ is bounded
and the contribution within scaled distance $\delta$ of the edges is
$O(\delta^2)+o(1)$. Thus the scaled difference of the nested free
means is $o(1)$ in expectation on $G_s$ and Markov's inequality
applies to the nonnegative difference of the sums. Send $J_0$ to
infinity. This proves \eqref{eq:29}, also for signed tests by splitting and for
continuous tests vanishing at the endpoints by uniform approximation.

Take $f=\phi$ and use $g=D\phi(x/D)+O_A(1)$ and \eqref{eq:11} to obtain the
first assertion. For large fixed $q$, the semigroup in \eqref{eq:29} equals
projection onto $\phi$ up to a uniformly exponentially small term for
bounded tests. Indeed the second Dirichlet eigenvalue is strictly
larger, giving the estimate in $L^2$ by the spectral theorem, and one
unit of heat maps $L^2$ to bounded functions by Gaussian domination.
Take $s=t-\lfloor qD^2\rfloor$, then let $q$ grow, using tightness of
$D\mu_s(1)$ on $G_s$. This proves \eqref{eq:28}, uniformly over bounded
equicontinuous families with a common compact interior support by a
finite net.

\subsection{Removing unlikely path segments}\label{sub:paths}

We prove for every compactly supported Lipschitz $f$ and also for $q_R$
that
\begin{equation}\label{eq:30}
 \one_{G_t}D^3(\mu_t^i(f)-p_t^i\mu_t(f))\longrightarrow0
                  \quad\text{in }L^1,\qquad (t-r)/D^2\to\infty .
\end{equation}
Set $s=t-\lceil D^2\rceil$. Since $(t-r)/D^2\to\infty$,
we still have $(s-r)/D^2\to\infty$ for the use of \eqref{eq:28} below. We can replace $p_t$ by $p_s$ by \eqref{eq:29}
and the lower bound. First take $f$ nonnegative supported in $[-F,F]$.
Drop paths with an observation below $-J_0$ from $s$ on, $J_0>F+2$.
At the last such time use its mass bound and then \eqref{eq:7} with lower
constraint after the entrance step. The scaled expected loss is at most
\[
                 C_F(1+J_0)e^{-J_0}\sum_{j\ge1}j^{-3/2}.
\]
Restrict the start smoothly by $w_0(x/D)\in[0,1]$, supported in
$[\delta,1-\delta]$ and one on $[2\delta,1-2\delta]$.
The scaled cost on $G_t$ is $O_{F,J_0,A}(\delta^3)+o(1)$ by \eqref{eq:10}
and \eqref{eq:7} using the nearer initial edge and final lower edge. The bin
at positive height $y$ near the lower edge costs at most
$C_{F,J_0}(1+y)^2/D^3$ after scaling, and the calculation at the
upper edge uses $H-y$.

Impose $x\le C_*=D-M\log D$ and the inner suppression along the
tracked paths only. For Brownian motion test the ceiling on a grid
of spacing $1/\lceil D^8\rceil$, keeping the lower floor at integer
times. For a walk both restrictions are at integer times. The loss for suppression in II is $o(1)$ after
scaling. In the outer free strip the products of mean multipliers
differ relatively by $O_{M,A}(\log D/D)$ on each path. The outer
endpoint kernel is $O_{F,J_0}(D^{-2})$ by \eqref{eq:7} and the expected starting
mass on $G_s$ is $O(D^{-1})$. The bound follows by computing the
difference of nested free means, since no upper-suppressed batch
occurs on $G_t$.

For the upper cutoff, paths visiting $(C_*,\infty)$ by
$t-\lceil\epsilon D^2\rceil$ contribute $o(D^{-1})$ expected mass
at that intermediate time for fixed
$0<\epsilon<1/2$, by subtracting the two outer-strip means with ceilings
$H,C_*$, using the same invariance principle with endpoint test one.
For Brownian paths the smaller ceiling may be imposed continuously.
The remaining kernel to the compact test costs $O_{F,J_0,\epsilon}(D^{-2})$,
so early visits cost $o(D^{-3})$ before scaling.

For Brownian motion detect late visits by the first
integer height above $C_*-\log D$ in the final portion. A visit with
no such integer observation costs less than every inverse power of $D$
by the unit Gaussian maximum bound and a union bound.
For a walk use the first late observation above the ceiling.
In either case include the start of the final portion if it is
already high. The expected tilted mass at this first observation
is $O(D^{-1})$ by \eqref{eq:3}, summing disjoint first hits under the tilted
walk from the starting population. For remaining duration $1\le j\le
\lceil\epsilon D^2\rceil$ the endpoint kernel costs at most
$C_{F,J_0}(1+j)^{-1}e^{-cD/\sqrt{1+j}}=o_\epsilon(1)D^{-2}$
in the successive limits by \eqref{eq:7}. Zero duration contributes nothing.
This proves the reduction.

\subsection{The observed thresholds and their tests}\label{sub:thresholds}

\paragraph{Discrete generations.}
Track the restricted group with its inherited start multiplier along
the actual population. At a step use the largest deleted height $b_j$
or $-\infty$ if none. At a tied cutoff let $\gamma_j$ be the fraction
of that level retained, from the entire child population. Above the
cutoff keep all children and below it none. With independent keys,
conditional on the pre-key children and tags, the retained subset at the
level is uniform of its specified size. The tagged weighted error
relative to multiplication by $\gamma_j$ has conditional variance at
most the sum of squared tagged weights at that level, by the sampling
without replacement formula. This is at most $e^{C_*-D}$ times the total
tracked free weight below $C_*$. Its conditional expectation given the
preceding generation is at most $C e^{C_*-D}\mu_j(1)$ by \eqref{eq:3}.
The assertion is vacuous when the level is outside the tracked strip.

Consequently, for the total and each colour, the terminal test equals,
up to $o_{\Pr}(D^{-3})$ on $G_t$, its initial weighted integral against
the kernel with the recorded thresholds, fractional retentions and
extra restrictions. Indeed at each step take the inner-suppressed
free children of the \emph{current actual tagged group}, before overall
selection. Their interval error is $O(D^{-20})$ with simultaneous high
probability by \eqref{eq:12}, \eqref{eq:13}, the quantile argument and $M>500/(p-1)$,
stopping on violation of the mass bound. The tie error has the same
tolerance by the preceding variance bound. Insert the mean and the
signed errors into the recursion. The inner mean multiplier in II is
nonincreasing in the parent height, hence is a mixture of upper cuts,
including the whole line. The boundary fraction is a mixture of two
lower cuts. Fixing the increments and all these mixture choices leaves
an interval for the starting point. This propagates the interval errors
with total $O(e^{v(t-s)}D^2D^{-20})$, also for bounded variation tests.
For walks in I off affine lattices with arbitrary admissible label rules, bound the
retained measure above and below by the closed and open lower cuts.
The same recursion gives a sandwich by the two path kernels
for nonnegative tests, since every continuation preserves order. No law is
conditioned on the future recorded sequence.

\paragraph{Regularity of the discrete kernels.}
Write $Q(x)$ for any of these kernels applied to $f$. For arbitrary
deterministic sequences $b_j\le B$ and fractions in $[0,1]$,
$D^2Q(Dz)$ is uniformly bounded on the compact interior by \eqref{eq:7}.
It is asymptotically equicontinuous there, restricting in the affine
case to the \emph{compatible grid of initial heights}. The two extreme kernels
in the non-affine sandwich differ by $o(D^{-2})$ uniformly there.
We detail both assertions.

For initial $z\in[\delta/2,1-\delta/2]$ ignore all restrictions and
suppression over the first $\lfloor\sigma D^2\rfloor$ steps with
$0<\sigma<1/3$, retaining the constant mass factor $e^{v\lfloor\sigma
D^2\rfloor}$. The scaled error is at most
$C_{J_0,F}(\sigma/\delta^2+\sigma)+o(1)$ by the maximal inequality,
the $O(D^{-2})$ bound on each suppression probability under the weighted
kernel, and \eqref{eq:7} on the remainder, allowing its first step unrestricted.
For the remaining steps, fix increments and auxiliary mixture choices.
For any terminal interval within $[-F,F]$ the possible positions at the
split form an interval of width at most $2F$. Nonemptiness requires reverse survival from $F$ above $-J_0$ for the last steps back to
the split, excluding the split if necessary. This costs $O_{J_0,F}(1/D)$
by the half-line estimate in Section~\ref{sub:interval}, independently of the first
block. Ignore suppression in bounding this probability.

In particular the reverse estimate concerns only the increments
after the split, even if the interval of admissible positions is a
singleton. For fixed $\sigma$, the first-block probability of the resulting
interval changes by at most
\[
 \frac{C_{\sigma,F}}{D}|z-z'|+o(D^{-1})
\]
when the start changes from $Dz$ to $Dz'$. In the non-affine case
apply the uniform interval limit and the bounded derivative of the
scaled Gaussian. In the affine case the two starts differ by a multiple
of the maximal span, so exactly the same terminal grid is tested,
with a bounded number of points, and the point limit gives the bound.
For non-affine open versus closed choices, the difference for fixed
remaining increments is confined to at most two endpoints of the split
interval (including a possible singleton), with probability $o(D^{-1})$.
These bounds multiply by the reverse survival factor. Integrate
interval tests for $f$ by bounded variation, then let $\sigma$ decrease
after taking the modulus of continuity. This proves both assertions.
In the affine case interpolate between consecutive compatible starting
heights in scaled coordinates, of mesh $h/D$. The estimates give
finite uniform nets by interpolation on a fixed fine mesh in either case.
In particular no translate of a finite convolution is required to be
close in total variation to the original convolution.

\paragraph{Deletions within a Brownian unit.}
On the fine grid track only the tagged group. Prune its members
exactly as in the full population and impose the extra upper grid
and lower integer restrictions. Let $b_j$ be the largest deletion
height during grid step $j$, or $-\infty$ if there is no deletion.

In Brownian motion, except on a set of probability tending to zero, every free
ancestral segment within each grid step from a current particle moves by at most
$h_D=D^{-2}$ from its starting height, including free continuations of deleted
segments. Indeed there are polynomially many grid steps, at most $N$ starting trees
per step, and the expected bad endpoint count per tree is bounded by $C\exp(-cD^4)$
by the Gaussian maximum bound. Thus every free endpoint above $b_j+3h_D$ has survived
selection and every actual endpoint is at least $b_j-3h_D$. For the second assertion
use the instant of the largest deletion, when all survivors are at or above it. For
the first assertion, a deleted ancestor would have height at most $b_j$ and its
continuation could differ from it by at most $2h_D$. Both assertions allow multiple
deletions in a step.

For each step use the conditional free mean from the actual current tagged group. Its
interval error on $(-\infty,C_*]$ is at most $C D^{-20}$ simultaneously with
probability tending to one. Indeed the total tagged tilted mass is at most $D^{20}$
throughout with probability tending to one on $G_s$, by~\eqref{eq:3} over this
window and a union bound over $O(D^{10})$ times starting on $G_s$. Now use
the one-step form of \eqref{eq:12} and the quantile argument of
Section~\ref{sub:concentration} with $\eta=D^{-20}$, $e^{C_*-D}=D^{-M}$.
The exceptional probability is $O(D^{100-M})$ per step on this mass bound. These assertions apply to the total retained
group and to each colour separately.

Consequently the retained endpoint test is bounded above and below by applying to the
initial weighted measure the tilted path kernels with the recorded thresholds lowered
and raised respectively by $3h_D$, intersected with the
extra restrictions, up to $o(D^{-3})$ error. To verify this precisely, at each step
use the two membership inclusions for the free measure restricted to the upper and
lower allowed intervals. Substitute the free mean plus its signed interval error.
More explicitly, let $\eta_j$ denote a retained measure at grid point $j$, $\zeta_j$
the free error at the next point, and $I_j^+\subseteq I_j^-$ the strict and relaxed
allowed intervals at that point. With $\mathcal K_{\Delta_j}$ denoting the free
tilted kernel for the step length, we have the measure inequalities
\[
 (\eta_j\mathcal K_{\Delta_j}+\zeta_j)|_{I_j^+}
   \ \le\ \eta_{j+1}\ \le\
 (\eta_j\mathcal K_{\Delta_j}+\zeta_j)|_{I_j^-}.
\]
Here an error is used only below $C_*$. Iterate with the positive subsequent kernels,
fixing the realized thresholds in the iteration. The errors for an endpoint interval
add by the interval observation in Section~\ref{sub:concentration}, with total
$O(D^{10}D^{-20})$ times a bounded factor. The same holds for $f$ by bounded
variation. This argument uses no assertion of independence conditional on the
thresholds.

For any deterministic
sequence $b_j\le B$, write $Q(x)$ for the path kernel applied to $f$ with these
thresholds and extra restrictions. The functions $D^2 Q(Dz)$ are uniformly bounded
and asymptotically equicontinuous on $[\delta/2,1-\delta/2]$, also if the extra
restrictions are moved by at most one. Boundedness follows from lower integer
survival in~\eqref{eq:7} at the endpoint, omitting the forward factor.

To check equicontinuity ignore all constraints until $s+\lfloor\sigma D^2\rfloor$,
$0<\sigma<1/3$. This changes the scaled kernel by at most
$C_{J_0,F}\sigma/\delta^2+o(1)$ uniformly, since exiting any constraint from this
interior set requires a displacement at least $\delta D/4$ and the remaining endpoint
kernel is bounded by $C_{J_0,F}D^{-2}$ for every start (allow an unrestricted first
step). Use the maximal inequality under the tilt. For the modified kernel, the scaled
first transition densities are translation continuous in $L^1$ uniformly as
$D\to\infty$ by the Gaussian density. Send $\sigma$ down after taking the modulus. This proves the
asserted uniformity. Asymptotic equicontinuity suffices for the finite-net argument,
by interpolation on a fixed fine mesh.

\paragraph{Translation of both boundaries.} In the Brownian sandwich the two scaled kernels differ by $o(1)$ uniformly on the
interior. To see exactly how both boundaries enter, set $c_j=b_j$ with $c_j$ raised
to at least $-J_0$ at integer times. Write $Q_{c,C_*}f(x)$ for the kernel with all
these lower thresholds and grid ceiling $C_*$. With $h=3h_D$ we can use wider sandwich
bounds by moving the combined thresholds to $c_j\pm h$. Translation of every height
gives the identities
\[
\begin{aligned}
 Q_{c-h,C_*}f(x)&=Q_{c,C_*+h}[f(\cdot-h)]\,(x+h),\\
 Q_{c+h,C_*}f(x)&=Q_{c,C_*-h}[f(\cdot+h)]\,(x-h).
 \end{aligned}
\]
Changing the ceiling in the right sides back to $C_*$ costs $o(D^{-2})$ uniformly for
an interior start. Every path in the difference stays below $H$ at integers and
reaches at least $C_*-h$ at some grid point. Apply the early and late visit calculation
above with unit starting mass in place of $O(1/D)$, and with floor $-J_0-1$. The
terminal translation costs $O(hD^{-2})$ by compact support and the Lipschitz bound.
Equicontinuity in the starting height now proves the claim. This treatment permits
the thresholds to have been chosen after seeing every tagged child.

\paragraph{Cancellation for both models.}
For $s=t-\lceil D^2\rceil$ we have $(s-r)/D^2\to\infty$.
Apply \eqref{eq:28} at $s$ to $w_0(z)D^2 Q(Dz)$ using these nets. The expression
\[
 D(\mu_s^i-p_s^i\mu_s)\big(w_0(x/D)D^2 Q(x)\big)
\]
tends to zero in probability on $G_t$ since $Z_s^i=p_s^i Z_s$.
The same holds with the random recorded tests even when correlated
with all the colours. In the sandwich case use also the uniform kernel
difference and tightness of $D\mu_s(1)$. Let $\delta\downarrow0$ and
then $J_0\to\infty$. The bound \eqref{eq:14} and cap yield boundedness on $G_t$
after scaling and hence \eqref{eq:30} in $L^1$. Approximation by compact
truncations gives $q_R$. On the right use \eqref{eq:14} through $D/8$ and
bounded mass above, and on the left the cap and exponential tail.

\subsection{Uniform sampling}\label{sub:counts}

Assume throughout this subsection that the colours assigned at $r$
are inherited without reassignment up to $t$ and that
$(t-r)/D^2\to\infty$. In particular, for every fixed integer $h\ge0$,
the earlier time $s_h=t-h-\lceil D^2\rceil$ satisfies
\[
    \frac{s_h-r}{D^2}=\frac{t-r}{D^2}
        -\frac{\lceil D^2\rceil+h}{D^2}\ \longrightarrow\ \infty .
\]
Thus $s_h\ge r$ eventually and the relaxation estimate is available
there.

By \eqref{eq:28} at $s_h$ with a nonzero nonnegative test bounded by one
and supported in $(1/3,2/3)$, and by $Z_{s_h}\ge m_*$, the mass is at least
$c/D$ on $[D/3,2D/3]$ at $s_h$, with high probability
on $G_t$. Run inner paths in $[B+1,C_*]$ from there to a fixed bin
starting at $B+3$ of width exceeding the affine span when present.
Keep Brownian paths continuously inside the strip.
The entrance bound gives mean at least $c'D^{-3}$ there at $t-h$.
By \eqref{eq:12}, \eqref{eq:13} the fluctuation times $D^3$ tends to zero. These are
actual paths on $G_t$ and their count is at least $c'' N$, with
$c''>0$ independent of fixed $h$.

For a walk retain, for comparison, among the first $J\wedge b$
ordinary children only those whose step in the moving frame is at
least $-c$. Here $J$ is the ordinary count.
Choose fixed $b,c$ so that
$\E(J\wedge b)\Pr(V+v\ge-c)>1$ with a uniform positive margin.
This is possible by supercriticality and the Gaussian limit in II. Starting with $c''N$
particles, at each step the count above the successively lowered floors
dominates the sum of these independent bounded successes capped at $N$.
A fixed growth factor strictly between one and their mean holds up to
the cap with high probability for finitely many steps. Choose $h$
large enough. Thus the entire left count tail below a fixed floor is
absent with high probability on $G_t$.

In Brownian motion take a fixed $h$ so the mean free count from $c''N$ roots exceeds
$2N$. For a desired error $\varepsilon>0$ choose a fixed lower floor far enough down that the
expected number of endpoints whose paths cross it is at most $\varepsilon^2 N$, by the
Gaussian maximum bound. If no deletion above this floor occurs, the free good paths
survive. With probability at least $1-O(\varepsilon)-o(1)$ there would then be more than $N$
such paths, contradicting the cap. At the first such deletion all particles are above
the floor, and a further fixed downward allowance ensures expected bad count at most
$\varepsilon^2N$ for the remaining time by the strong Markov property. Free count
concentration and Markov's inequality give a left tail fraction at most $\varepsilon$ except
with probability $O(\varepsilon)+o(1)$.

In either case \eqref{eq:14} and $M_t$ bound the upper count tail uniformly.
Let $C_t^i$ be the actual fraction of particles of colour $i$ at $t$.
On $G_t$,
\[
 C_t^i-p_t^i=L^3(\mu_t^i-p_t^i\mu_t)(e^{-x}).
\]
Apply \eqref{eq:30} to compact smooth truncations of $e^{-x}$, use
$L^3\sim D^3$ and then remove the truncations by the count tail
bounds. Boundedness gives
\begin{equation}\label{eq:31}
 \one_{G_t}(C_t^i-p_t^i)\longrightarrow0\quad\text{in }L^1,
 \qquad \frac{t-r}{D^2}\longrightarrow\infty
 \quad\text{with colours inherited from }r .
\end{equation}

To see what fails without the lag, take
$t=n_0+\lfloor L^3\rfloor$ and assign red at $r=t$ exactly on
$[D/3,2D/3]$. The count fraction is at most
$L^3 e^{-D/3}\mu_t(1)=o(1)$ on $G_t$. But the reproductive fraction
converges there to $I^{-1}\int_{1/3}^{2/3}\phi^2>0$.
Indeed apply \eqref{eq:28} to the total population with its single
colour from $n_0$, approximating the truncated $\phi$ from both sides
by continuous tests. Use $g=D\phi(x/D)+O_A(1)$ and $Z_t\ge m_*$.
This computation uses relaxation only for the total population.

\section{The transition and the sample}\label{sec:genealogy}

\subsection{Cancellation of the common drift}
Use canonical fractions $\bar p_n$ based on $D\phi(x/D)$ extended by
zero, with the same fallback convention. The difference from $p_n$
is $o_{L^1}(1)$ on $G_n$ by \eqref{eq:11}, bounded shape difference and the
lower bound. This removes dependence on the localization choices.

For $s\ge n_0$, $(t-s)/D^3\to u>0$, a palette assigned at $s$ and inherited
without reassignment up to $t$, and any
fixed positive vector $z$, we claim
\begin{equation}\label{eq:32}
 \left\|\E_s\log(\bar p_t\cdot z)
         -\beta^{-1}\log(\bar p_s\cdot z^\beta)\right\|_1\to0,
             \qquad\beta=e^{-\alpha_U u}.
\end{equation}
Here and below powers of a vector are componentwise. Put
$u_n=(n-s)/D^3$, $z_i(w)=z_i^{\exp[-\alpha_U(u_t-w)]}$, and use
\[
 F_n^{\rm rat}=\int_\epsilon^{H_{\rm L}}
       [\mathcal P_n(r\one)-\mathcal P_n(rz(u_n))]\,\frac{dr}{r}.
\]
Here $0<\epsilon<1<H_{\rm L}$ are fixed Laplace cutoffs.
The absolute value on every configuration is bounded by
$C_z=\log(z_+/z_-)$ with $z_-=\min(1,\min_i z_i)$,
$z_+=\max(1,\max_i z_i)$. Both products lie between the scalar
products at $rz_-$ and $rz_+$. Translating the log integration
interval for a monotone function valued in $[0,1]$ proves the bound.

Write $a_n'=p_n\cdot z(u_n)$ and $Q_n=D^3\mu_n(q_R)$. Differentiate
$z_i$ to obtain $\dot z_i=\alpha_U z_i\log z_i$. Apply \eqref{eq:27} at
the next parameter. This cancels individual $\log z_i$ terms. Replace
$D^3\mu_n^i(q_R)$ by $p_n^i Q_n$ using \eqref{eq:30}. In a sum of increments the
first $\lceil D^{5/2}\rceil$ replacements cost $O(D^{-1/2})$ by the
uniform bound on $Q_n$. For the remainder $(n-s)/D^2\ge D^{1/2}$, so \eqref{eq:30} applies along every
such sequence with $r=s$. This proves uniform vanishing of the
expected replacement errors on that range by contradiction. Consequently the conditional
free increment times $D^3$ is, in averaged absolute expectation on
$G_n$ up to errors vanishing as $N\to\infty$ and then $P\to\infty$,
\[
 \int_\epsilon^{H_{\rm L}}\!
    [e^{-r Z_n}-a_n'e^{-r a_n' Z_n}]
    [Z_n(b_R+\alpha_U\log r)-\sigma_0 Q_n]\,dr .
\]
Extending the integral to $(0,\infty)$ cancels the constant term since
both prefactored exponentials have integral $1/Z_n$. Changing variables in the logarithmic term gives, for $A=a_n'$,
\[
 \alpha_U\int_0^\infty e^{-v}
      [\log(v/Z_n)-\log(v/(AZ_n))]\,dv=\alpha_U\log A .
\] The extension error
is bounded by
$C_{K,m_*,z}(1+R)[\epsilon(1+|\log\epsilon|)+(1+H_{\rm L})e^{-c H_{\rm L}}]$.
Also $F_n^{\rm rat}=\log a_n'$ in the same limiting $L^1$ sense as
the cutoffs are removed, by \eqref{eq:27} and the integral of the difference of
exponentials divided by $r$.

Multiply by any $\mathcal F_s$-measurable variable of modulus at most
one and discount by $e^{-\alpha_U u_n}$. Sum the discounted increments
from good states, including the step entering the first failure. The
discount change cancels the last drift term. The mixed error is
negligible since the sum of the absolute expected conditional drifts
at fixed cutoffs is bounded. For Brownian motion integrate \eqref{eq:deletions} with
$\lambda_+=rz_+$ against $dr/r$ and sum over the horizon. Low
deletions cost at most $C_{T,z} H_{\rm L} e^B e^{-c(R-B)^2}$ in
expected absolute error. In both models the first high deletion
costs at most $2C_z$ times its probability. The stopped endpoint can be replaced by the deterministic
endpoint at cost $O(C_z\Pr(G_t^c))$, also allowing initial failure.
Choose $R>B+2$ and $\epsilon=e^{-R}$, $H_{\rm L}=e^R$.
Take $N\to\infty$, then $P\to\infty$, then $R\to\infty$.
Both the low-deletion error and the tail bound for the integral
vanish in this order. Replace endpoint fractions by the canonical
ones and let localization failure decrease to zero. The bound is uniform in the multiplier of
modulus one. Taking the supremum proves \eqref{eq:32}, including its conditional
$L^1$ formulation. We may use actual counts at the terminal
endpoint because the last assignment was at $r=s$ and
$(t-s)/D^2\sim uD\to\infty$. Thus \eqref{eq:31} applies to the
unchanged palette. The logarithm is Lipschitz on the compact range
of the positive test, and conditional expectation contracts $L^1$.
We make no such substitution at the assignment time.

\subsection{The stable transition kernel}

For $0<\beta<1$ and a probability vector $p$, take independent nonnegative stable
variables $S_i$ with Laplace transforms $\exp(-p_i r^\beta)$, zero when $p_i=0$.
Equivalently sum Poisson atoms of intensities $p_i\beta
y^{-1-\beta}dy/\Gamma(1-\beta)$. These sums are finite almost surely by integration
of $1\wedge y$, and their total is positive. Write $K_\beta(p,\cdot)$ for the law of
$S_i/\sum S_j$. Frullani's identity and the two Laplace transforms give
\begin{equation*}\tag{F}\label{eq:frullani}
\int\log(q\cdot z)K_\beta(p,dq)=
                \beta^{-1}\log(p\cdot z^\beta).
\end{equation*}
Indeed for each realization the difference of exponentials integrated with $dr/r$ has
one sign and absolute integral at most $\max_i|\log z_i|$. Use $r^\beta$ as variable
in the expectation. The resulting integral is
$\beta^{-1}\int_0^\infty(e^{-v}-e^{-(p\cdot z^\beta)v})\,dv/v$.

The closed linear span of $1,\log(q\cdot z)$ on the simplex contains all polynomials
by finite differences at $z=\one$, with uniform Taylor remainders. For example, the mixed derivative with respect to $z_{i_1},\ldots,z_{i_j}$ at $\one$ equals
$(-1)^{j-1}(j-1)!\,q_{i_1}\cdots q_{i_j}$. Polynomial approximation therefore gives
density in the continuous functions. Formula \eqref{eq:frullani} gives continuity in
$p$, and~\eqref{eq:32} yields conditional $L^1$ convergence against every
fixed continuous test to this probability kernel applied at the initial $\bar p_s$.
This is a transition estimate tested on the true histories. Repeated applications
with bounded factors are justified by $L^1$ contraction and continuity. Composition
of two such kernels multiplies their parameters, directly by~\eqref{eq:frullani}.
Indeed applying $K_{\beta_1}$ to the $K_{\beta_2}$-average of the log
test yields $(\beta_1\beta_2)^{-1}\log(p\cdot z^{\beta_1\beta_2})$.

\subsection{Integer observations and the marking argument}
\begin{proof}[Proof of Theorem~\ref{thm:integer} and Proposition~\ref{prop:triangle}]
First take integer cuts whose limiting ages are distinct and positive.

At each cut give the particles present independent marks uniform in
$\{1,\ldots,m_1\}$ and append to their previous marks, in forward chronological
order. For each fixed alphabet and fixed number of cuts this is a finite palette. At
a marking time the maximal individual canonical weight divided by its sum goes to
zero in probability. On a localization use \eqref{eq:10} in the last fixed
distance of the upper edge, the bound $C(1+D-x)e^{x-D}$ below it for $0\le x\le D$,
and the lower bound together with~\eqref{eq:11} for the denominator. Then send the
distance and the localization accuracy to their limits.

Indeed, if $\omega_j$ are the normalized canonical weights,
the conditional variance of the fraction assigned to a fixed new
mark within one old colour is at most $\sum_j\omega_j^2\le\max_j\omega_j$.
This gives, simultaneously for all colours, the replacement
of each fraction $p_i$ by the $m_1$ fractions $p_i/m_1$ up to $o_{\Pr}(1)$. This holds
also at the first cut when there was just one colour. Iterate
\eqref{eq:32} and~\eqref{eq:frullani} between cuts. In the final interval
the word assigned at the last cut $r$ is inherited without further
marks and $(\tau_N-r)/D^2\to\infty$ by its positive limiting cubic age.
Use \eqref{eq:31} there to pass to \emph{counts} at the terminal time. The probability of any fixed ordered list of terminal colours under
independent sampling is a monomial in the final count fractions. This gives
convergence of all finite mark arrays. For fixed $k$, replacing only the terminal draw
by independent uniform draws costs at most $\binom{k}{2}/N$ in total variation. No
other draw in the selected system has been changed.

We now identify the backward transition. The sampling formula is the stable
Poisson--Dirichlet formula \cite{PY}. We include the calculation to specify the
labelled probabilities. In the Poisson construction of $K_\beta$, ignore colours and
then give each atom an independent initial colour of law $p$. Sample $b$ times from
the normalized atoms. For a specified partition into $d$ groups with sizes
$n_1,\ldots,n_d$, equality of the sampled atoms has probability
\begin{equation}\label{eq:33}
P_\beta(n_1,\ldots,n_d)=
 \frac{\beta^{d-1}\Gamma(d)}{\Gamma(b)}
           \prod_{i=1}^d\frac{\Gamma(n_i-\beta)}{\Gamma(1-\beta)}.
\end{equation}
Use $s^{-b}=\int_0^\infty r^{b-1}e^{-rs}dr/\Gamma(b)$ for the total mass. Summing
over ordered distinct atoms by the Poisson factorial moment formula gives the
integrand $e^{-r^\beta}$ times
$\prod_i[\beta\Gamma(n_i-\beta)r^{\beta-n_i}/\Gamma(1-\beta)]$ before the prefactor.
The remaining integral is $\int_0^\infty r^{d\beta-1}e^{-r^\beta}dr=\Gamma(d)/\beta$,
which gives \eqref{eq:33}.

The $d$ distinct atoms have independent colours of law $p$, regardless of their
sizes. Thus in the limiting colour experiment one goes backwards by~\eqref{eq:33},
gives each resulting block an independent fresh mark at that cut, and continues with
the older colours on those blocks. This describes joint mark arrays by induction,
including previously merged coordinates.

At each original cut and each limiting cut the chance of a false equality of distinct
sampled ancestors' marks is at most $\binom{k}{2}/m_1$. In the original model this
follows by conditioning on the whole unmarked forest and terminal sample. Send
$m_1\to\infty$ after $N$. The joint partitions consequently have transitions
\eqref{eq:33}. They form a semigroup by the composition identity above applied with
arbitrarily large alphabets.

At duration $u\downarrow0$, $\beta=e^{-\alpha_U u}=1-\alpha_U u+O(u^2)$. Each
nonsingleton factor in~\eqref{eq:33} is $(1-\beta)(n_i-2)!+O_b((1-\beta)^2)$, by
the Gamma recursion. This gives $\alpha_U I_{bj}$ for one specified group and zero
instantaneous rate for two groups. The all-singleton probability is $\beta^{b-1}$.
This is the finite-state generator of the asserted coalescent. Since $D^3/L^3\to1$,
the clock is as stated, with $\alpha_0=\pi^2a$ in I and
\eqref{eq:4} in II.

If two or more cuts have the same limiting age, use the earliest and latest of them.
For each cut separately the expected number of blocks converges to the same value, by
the one-cut result when that age is positive. The partitions for the same sample are
ordered by refinement, so the difference of these expectations bounds the probability
of any discrepancy in the group. For cuts with limiting age zero compare to the
terminal singleton partition and a cut of fixed scaled age $\delta>0$, then let
$\delta\downarrow0$. Thus repeated and zero limiting ages require no comparison immediately
after marking. This also covers arbitrary rounding at the endpoints.
\end{proof}

\subsection{A noninteger terminal time for Brownian motion}

Moving a cut for one fixed sample produces ordered partitions.
Changing the terminal observation changes the sampling population.
Even a unit time interval can replace a positive fraction of its
members. We therefore propagate the colour counts over the last
fraction of a unit before comparing any cuts.

\begin{proof}[Proof of Theorem~\ref{thm:continuous}]
Write $\tau_N=n+v_0$. First keep all earlier cuts integral, with
strictly positive distinct limiting ages. From the last marking time
$r$ to $n$ there is then a positive limiting gap on the cubic scale.
The resulting finite palette is inherited throughout $[r,n+v_0]$ and
$(n-r)/D^2\to\infty$. In particular \eqref{eq:30} and \eqref{eq:31}
are available at $n$.
We prove that the terminal fraction $C_{n+v_0}^i$
may be replaced by $p_n^i$ on a localization, uniformly in the
deterministic choice $0\le v_0<1$.

\medskip\noindent\emph{Step 1. Interval cancellation for the unweighted
population.}
At the integer time $n$ use the empirical probability and its signed
colour discrepancy
\[
 \nu^{\rm c}=\frac1N\sum_{j=1}^{N}\delta_{x_j},\qquad
 \nu_i^{\rm c}=\frac1N\sum_{j:\,c(j)=i}\delta_{x_j},\qquad
 \sigma_i=\nu_i^{\rm c}-p_n^i\nu^{\rm c} .
\]
For a compactly supported Lipschitz function $f$,
\[
 \sigma_i(f)=L^3(\mu_n^i-p_n^i\mu_n)(e^{-x}f)
       =o_{\Pr}(1)\quad\text{on }G_n
\]
by~\eqref{eq:30}. The count tails in Section~\ref{sub:counts} give tightness on
$G_n$. We also need control of all short intervals. For each
$\varepsilon>0$ we claim
\[
 \lim_{d\downarrow0}\limsup_{N\to\infty}
 \Prob\!\left(G_n\cap
  \left\{\sup_x\nu^{\rm c}([x-d,x+d])>\varepsilon\right\}\right)=0 .
\]
Dominate the actual count by the free \emph{one-unit} Brownian forest
from time $n-1$. Conditional on $\cF_{n-1}$, its count in any fixed
interval of length $d$, divided by $N$, has expectation at most $Cd$
by the Gaussian density. Its variance is at most $C/N$ by independence
of the roots and the second moment of the unit Yule count. On a fixed
compact interval a mesh of spacing $d$ covers every interval of
length $2d$ by a mesh interval of length at most $4d$. Apply Chebyshev's
inequality on this finite mesh before sending $d$ to zero, and use
tightness for the tails. This proves the claim. Since
$|\sigma_i|\le\nu^{\rm c}$, moving the two endpoints to the mesh and smoothing
each of the finitely many resulting indicators incurs only short-interval
and tail errors. Consequently
\[
          \|\sigma_i\|_{\mathcal I}=o_{\Pr}(1)\quad\text{on }G_n .
\]

\medskip\noindent\emph{Step 2. The actual deletions in the last fraction.}
For $v_0=0$ equation \eqref{eq:31} already suffices. Otherwise divide $v_0$ into
$\lceil v_0D^8\rceil$ equal steps of length $\Delta\le D^{-8}$.
In moving coordinates the free count kernel is
\[
 \mathcal A_\Delta f(x)
   =e^\Delta \E f\big(x+\sqrt{2}\,B_\Delta+(v-2)\Delta\big),
\]
where $B$ is standard Brownian motion. As in Section~\ref{sub:thresholds}, let $b_j$ be
the largest deletion height during step $j$, or $-\infty$ if there
is no deletion. With probability tending to one, all segments stay
within $D^{-2}$ of their starting heights. The same bound includes
free continuations from deleted lines, since the failure probability
is at most $CND^8\exp(-cD^4)$. With $h=3D^{-2}$, every free endpoint
above $b_j+h$ survives and all actual endpoints are at least $b_j-h$.

Given the starting configuration of a step, the free count divided
by $N$ has variance at most $C/N$ on each fixed interval. Its mean
measure is diffuse and has total mass at most $e^\Delta$. Use the
quantile construction of Section~\ref{sub:concentration} at tolerance $D^{-20}$. There are
$O(D^{20})$ quantiles and the failure probability at each is
$O(D^{40}/N)$. Over all steps and the fixed palette the probability
of failure is $O(D^{68}/N)$. Thus all interval errors are
$O(D^{-20})$ simultaneously. The product of the mass factors is
$e^{v_0}\le e$, so the total propagated error is $O(D^{-12})$.

\medskip\noindent\emph{Step 3. A single threshold in the starting height.}
There is no auxiliary floor or ceiling in this last interval.
Iterate the two inclusions with the recorded thresholds, as in
Section~\ref{sub:thresholds}. For fixed increments let $S_j$ be their cumulative displacement
in the moving coordinates. The admissible starts for the common
thresholds form the half-line with endpoint
$\max_j(b_j-S_j)$. Raising and lowering all thresholds by $h$ changes
this half-line only on an interval of length at most $2h$. If no
deletion occurred both tests accept every start. The two resulting
count bounds for $\nu^{\rm c}$ differ by at most
$e\sup_x\nu^{\rm c}([x-h,x+h])$, apart from the propagated error. The same
bound holds for $\nu_i^{\rm c}$. The signed contribution for a common
threshold is bounded by $e\|\sigma_i\|_{\mathcal I}$.
These are pathwise estimates after the thresholds have been recorded.
Since the actual total count divided by $N$ is exactly one, we obtain
\[
 \one_{G_n}\big(C_{n+v_0}^i-p_n^i\big)\longrightarrow0
      \quad\text{in }L^1
\]
by Step 1 and boundedness. All probability bounds are uniform in the
deterministic fractional part.

Replace $p_n$ by $\bar p_n$ on the localization and then let the
localization failure probability tend to zero. Thus
$\|C_{n+v_0}^i-\bar p_n^i\|_1\to0$. Apply \eqref{eq:32} up to $n$ in the last
gap of the marking argument, using these terminal counts.
This proves the assertion for integral earlier cuts.

Finally bracket each real cut between its neighbouring integer times,
using $n_0$ and the terminal observation at the ends when needed.
For the \emph{same} terminal sample the partitions are ordered by
refinement. At positive limiting age the expected block counts at the
two brackets have the same limit. At age zero use again a fixed small
scaled age and stochastic continuity at zero. A strict coarsening
reduces the number of blocks by at least one, so the probability of
any discrepancy at finitely many brackets tends to zero. This proves
the assertion also for repeated limiting ages and the oldest cut.
\end{proof}

\section{Subsequential clocks for a fixed family law}\label{sec:counter}

\begin{proof}[Proof of Theorem~\ref{thm:failure}]
The law of Proposition~\ref{prop:triangle} changes with $N$. To obtain one law,
we alternate two choices of population size. At the first size a
new batch changes the rate. At the second size the same batch is
part of a fixed bounded family law. We keep each subsequent batch
unlikely to occur in any of the earlier experiments.
Throughout take standard Gaussian displacements. For an offspring
law $\mathcal L$ write $p_N(\mathcal L)$ for the probability of a
pair merging between $n_0$ and $n_0+\lfloor L^3\rfloor$, with the sample
at the latter time. For a variance parameter $a$ let
$P_0(a)=1-e^{-\pi^2 a}$ and $P_U(a)=1-e^{-\alpha_U(a)}$. Both functions
are continuous for $a>0$ by the shooting argument.

Start with the deterministic count two, law $\mathcal L_0$. At stage
$j\ge1$ the previous law $\mathcal L_{j-1}$ is bounded and has mean
$m_{j-1}$. Choose an integer $N_j$ larger than all previously used
sizes. Form $\mathcal L_j$ by adding one independent batch according
to \eqref{eq:1} at $D_j=D(N_j)$ with this previous base. Take $N_j$ so large that
\begin{equation}\label{eq:34}
 \begin{aligned}
 D_j&\ge 2^{j+4},\qquad
 |p_{N_j}(\mathcal L_j)-P_U(2\log m_{j-1})|<2^{-j},\\
 \Pr(\text{new batch})\sum_{i<j}
     [N_i\,t(N_i)+M_i\,t(M_i)]&<2^{-j},\qquad
             t(N)=n_0(N)+\lfloor(\log N)^3\rfloor .
 \end{aligned}
\end{equation}
This is possible by the triangular limit for a \emph{fixed} base law and
the exponentially small batch probability. Then choose $M_j>N_j$
large enough that
\[
 |p_{M_j}(\mathcal L_j)-P_0(2\log m_j)|<2^{-j}
\]
by Theorem~\ref{thm:integer} for this bounded law. One can take the least qualifying
integers throughout. The argument gives existence without an
effective bound on those integers.
All the probabilities here concern finite trees
and plain Gaussian displacements. There is no conditioning of the law
on the future selected population.

Let $\xi=2+\sum_{j\ge1}K_j$ where $K_j$ are independent counts from
these batches, zero when absent. Their partial means give
$m_j=2\prod_{i\le j}(1-D_i^{-2})^{-1}\to m_\infty<\infty$, so
$\xi<\infty$ almost surely. We have
$\E K_j=m_j D_j^{-2}$ and
$\E[K_j\log^+ K_j]\le C m_j/D_j$. To check the sum, let
$K_0=2$ and take positive weights $r_j=2^{-j-1}$ summing to one.
Convexity of $x\log x$ gives, with $0\log0=0$,
\[
 \E[\xi\log\xi]
 \le\sum_{j\ge0}\E[K_j\log(K_j/r_j)]<\infty
\]
by applying it first to partial sums with zero for missing terms.
For $1<q<2$ apply the same convexity argument to
$x(\log^+ x)^q$ with value zero at zero. On the support of $K_j>0$,
$\log(K_j/r_j)\le C(D_j+j)$, so the sum is bounded by
$C_q(1+\sum_j D_j^{q-2})<\infty$. Smaller powers follow at once.
Conversely $K_j>0$ implies $K_j\ge e^{D_j/10}/(2D_j)\ge e^{D_j/11}$
for all large $j$. Since $\xi\ge K_j$ and $\log^+0=0$ by convention,
\[
 \E[\xi(\log\xi)^2]\ge\sum_{j\ {\rm large}}\E[K_j(\log^+ K_j)^2]
             \ge\sum_{j\ {\rm large}}\frac{m_j}{121}=\infty .
\]
Also $\E K_j^{1+\epsilon}\ge e^{\epsilon D_j/11}m_j/D_j^2$
for every $\epsilon>0$, so the fixed count has no moment of order
strictly above one.

For $N=N_i$ or $M_i$, couple the infinite and stage-$i$ laws by using
the same batches through $i$, displacements and tie keys at each actual
parent. Until a later batch occurs the forests agree. By \eqref{eq:34} the
chance of any discrepancy up to $t(N)$ is at most
$\sum_{j>i}2^{-j}=2^{-i}$, using at most $N t(N)$ parent draws.
The coupling is in the original spatial coordinates. The moving
coordinates for the two mean family sizes need not agree.
Thus along $N_i$ the fixed-law probabilities tend to
$P_U(2\log m_\infty)$ and along $M_i$ to $P_0(2\log m_\infty)$.
Their strict separation follows from \eqref{eq:4}. The fixed law has a positive
interior critical tilt $\sqrt{2\log m_\infty}$, and no extinction or
displacement irregularity. \end{proof}

\subsection{Varying the rate}

\begin{proof}[Proof of Theorem~\ref{thm:speeds}]
We first record how far the potential in Proposition~\ref{prop:triangle}
can be varied. Take a smooth nonnegative $w$ supported on
$[b,b']\subset(0,1)$ and positive inside, with arbitrary fixed integral
$\gamma>0$. Use \eqref{eq:1} with
$m_D=m_0/(1-\gamma D^{-2})$. The mean added count is
$m_D\gamma D^{-2}$, so the total mean is still $m_D$.
The conclusion of the proposition holds with this $U(y)=\int_{-\infty}^y w(u)\,du$.

Here are the changes in the estimates. Rounding in \eqref{eq:5}
costs a relative $O(De^{-(1-b')D})$ in the batch size.
The removed fraction is still the integral of $w$ over the removed
parameters divided by $D^2$, so \eqref{eq:5}--\eqref{eq:6} and the
inner comparison hold with constants depending on $w$. The crude
second moment in Section~\ref{sub:concentration} and \sect{prep}
is now $O(1+e^{(1-b)D})$, still $o(N)$. To retain exponential
concentration of the unrestricted outputs, choose $0<\eta<b/8$.
In the return argument use hot and cold thresholds $4\eta D$ and
$2\eta D$, with the smooth cutoff changing between them.
The clipped second moment factor through $4\eta D$ is now
$O(e^{-(b-4\eta)D})$. Estimate the mean change on
$[\eta D,5\eta D]$ by centring and above it by the tilted tail.
Returns below $\eta D$ cross a gap of at least $\eta D$.
Thus \eqref{eq:14} holds through $\eta D/2$ in place of $D/8$,
with $e^{-c\eta D/\sqrt{1+j}}$ in the return bound. Beyond this range both $L^3e^{-x}$ and $q_R(x)$
are exponentially small, and the total tilted mass is bounded on
the localization event.

The inner variance estimate \eqref{eq:13} uses only the cutoff and
bounded mean. The ordinary wave is unchanged. In \eqref{eq:23}
the integral already includes the full density $w$ of the added
mean divided by $m_D/D^2$. Use a compact neighbourhood of $[b,b']$
inside $(0,1)$ in \eqref{eq:24}. Off it the same two exponential
bounds apply, and at the top the added mean fraction is
$\gamma D^{-2}$. The Dirichlet and heat estimates require only a
fixed smooth bounded potential and a positive spectral gap.
Thus the coefficient in \eqref{eq:25} is still \eqref{eq:4}, and
the transition and sampling argument applies without change.

Fix $a>0$. For $n\ge3$ let $w_n$ be a smooth probability density
supported on $[1/n,2/n]$ and positive inside, and let $U_n$ be its
integral from the left. At fixed $n$ the rate for $\lambda U_n$
is continuous in $\lambda\ge0$ by shooting and starts at $\pi^2a$.
In fact
\[
                  \lim_{\lambda\to\infty}\alpha_{\lambda U_n}(a)
                            =a\pi^2 n^3 .
\]
To see this, normalize the positive ground state $f_\lambda$ in $L^2$
and write $E_\lambda$ for its eigenvalue. Testing with the first
sine on $(0,1/n)$ extended by zero gives
\[
 E_\lambda=\tfrac a2\|f_\lambda'\|_2^2+
 \lambda\int_0^1 U_n f_\lambda^2\le \tfrac a2\pi^2 n^2 .
\]
Along any sequence tending to infinity a subsequence converges
weakly in $H^1_0(0,1)$ and strongly in $L^2$ to a nonnegative unit
vector vanishing beyond $1/n$, since $U_n$ is strictly positive there.
Its restriction belongs to $H^1_0(0,1/n)$ by continuity.
Poincar\'e and lower semicontinuity force equality in the limiting
energy bound. Hence $E_\lambda\to a\pi^2n^2/2$ and the unique
limit on $(0,1/n)$ is $\sqrt{2n}\sin(n\pi y)$. To recover the
boundary derivative, use the exact formula on this interval
\[
 f_\lambda(y)=f_\lambda'(0)\,\frac{\sin(k_\lambda y)}{k_\lambda},
 \qquad k_\lambda=\sqrt{2E_\lambda/a}.
\]
The $L^2$ limit gives $f_\lambda'(0)\to\sqrt{2n}\,n\pi$.
By the scale-invariant middle expression of \eqref{eq:4}, the rate
is $a f_\lambda'(0)^2/2$, as claimed.
In particular the profiles $\lambda w_n$ with
positive rational $\lambda$ give a dense set of rates in
$[\pi^2a,\infty)$ for \emph{every} $a>0$, without having to know
the final mean in advance.

\emph{One law for all the rates.}
List these countably many profiles as $v_j$ with each occurring
infinitely often. Include also the density of \sect{strip} infinitely
often. Write $\gamma_j=\int v_j$ and $V_j^*(y)=\int_{-\infty}^y v_j(u)\,du$.
As in \eqref{eq:34}, start with two children and add independent
batches $K_j$ at increasing sizes $N_j$, using profile $v_j$ and
the previous bounded law as base. Set $D_j=D(N_j)$,
$m_j=m_{j-1}/(1-\gamma_j/D_j^2)$ and $a_j=2\log m_j$.

At stage $j$ require total variation error below $2^{-j}$ from the
coalescent of speed $\alpha_{V_j^*}(a_{j-1})$ for all $k,d\le j$,
all integer terminal times with
$1/j\le(\tau_N-n_0)/L^3\le j$, and all $d$ integer cuts in the
allowed range, comparing at their actual scaled ages. For fixed
$j$ this follows as $N\to\infty$ from the extended proposition. A violating sequence has a subsequence with convergent horizon and
ages, and the limiting coalescent is stochastically continuous on
a finite state space. Also impose
\[
 \Pr(K_j>0)\sum_{i<j} N_i
 \big(n_0(N_i)+\lceil i(\log N_i)^3\rceil\big)<2^{-j}.
\]
The probability decays exponentially in $D_j$ for the fixed profile.

Finally take $D_j\ge2^{j+4}$ so large that $\gamma_j D_j^{-1/j}\le2^{-j}$
and require every positive value of $K_j$ to exceed the maximum
possible preceding sum $2+\sum_{i<j}K_i$ and to satisfy
\[
 \sup_{K_j\le r\le 2K_j,\ r\in\mathbb N}g_*(r)
       \le 2^{-j} D_j^2/(1+\gamma_j).
\]
Indeed the least positive batch grows exponentially at each fixed
stage and $\log(2K_j)\le 2D_j$ on that event.
The means converge to a finite $m_\infty$ since
$\sum \gamma_j/D_j^2<\infty$. Thus $\xi=2+\sum K_j$ is finite almost
surely. On the event that $j$ is the last positive batch,
$K_j\le\xi\le 2K_j$. Using $\E K_j=m_j\gamma_j/D_j^2$, its contribution
to $\E[\xi g_*(\xi)]$ is at most $2m_j2^{-j}$, and that to the
$q$th logarithmic moment is $O_q(\gamma_j D_j^{q-2})$, summable for
each fixed $q<2$, $q\ge0$. The event of no batches costs a finite
constant. The repeated original profile forces divergence at $q=2$
by the lower bound in the proof of Theorem~\ref{thm:failure}.

The coupling in that proof protects the entire stage-$i$ horizon
with error at most $2^{-i}$. Along occurrences of any fixed profile
the speeds converge to its rate at $a_\infty=2\log m_\infty$ by
continuity. Given $c\ge\pi^2 a_\infty$, choose profiles with rates
at $a_\infty$ within $1/r$ of $c$, $r=1,2,\ldots$. For each choose
a successively later occurrence whose stage rate is within a further
$1/r$. These stages eventually cover every fixed sample size, number
of cuts and positive limiting horizon. Continuity in the speed and
ages gives the asserted joint laws.
\end{proof}

Theorem~\ref{thm:speeds} still holds if $g_*$ is nondecreasing and only
$\liminf_{n\to\infty}g_*(n)/(\log n)^2=0$. Indeed at stage $j$
take arbitrarily large integers $m$ for which this ratio is below
$2^{-j-2}/(1+\gamma_j)$, and take $N_j$ largest with $D_j\le\log m$.
The mesh of $D(N)$ tends to zero, so $D_j\sim\log m$ and
$2K_j\le 2e^{D_j}/D_j\le m$. Monotonicity gives the required supremum
bound, and all other stage conditions hold for sufficiently large $m$.
Thus if finiteness of $\E\Phi(\xi)$ for a finite increasing convex
$\Phi$ with $\Phi(0)=0$ guarantees even convergence of the Gaussian
pair probability at cubic age one for all finite-mean laws on $\{2,3,\ldots\}$, then necessarily
$\Phi(n)\ge c_0' n(\log n)^2$ eventually for some $c_0'>0$.
Apply the preceding observation to $g_*(n)=\Phi(n)/n$.

\section{Why label rules need care on a lattice}\label{sec:ties}

A fixed tie rule independent of the auxiliary marks can still use the
family labels. We give an example where the limiting \emph{pair} law changes.
Use two children, $X\in\{0,1\}$ and $q=\Pr(X=1)=e^{-4000}$. There is
a unique interior critical point since $u\kappa'(u)-\kappa(u)$ increases
from $-\log2$ to $-\log(2q)>0$. Write $c_*=\kappa(\theta)/\theta$.
Evaluating the quotient at $u=2000$ gives $c_*<10^{-3}$.
Let $\alpha=\pi^2 a$, $T_1=\log2/\alpha$.

Run with neutral keys and let $b_t$ denote the minimum in \emph{original}
coordinates. It never decreases. For each $N$ choose a deterministic
$t_N\in[n_0+T_1 L^3,n_0+2T_1 L^3]$ maximizing the probability of
$b_{t-1}=b_t=b_{t+1}$, breaking any ambiguity by the earliest time.
This probability is at least $1-4c_*-o(1)$. Indeed, if $v_1$ is the last index, at most
$2b_{v_1+1}$ triples can fail to be flat since each increase can spoil
two triples. By free exponential moments and Jensen the expected
maximum there is at most
$c_*(v_1+1)+L/\theta$. Average over the interval.

On a flat triple let $\varrho N$ be the number of children retained at the
bottom at time $t=t_N$. All $2N$ children have height at least
$b_{t-1}$, so there are $(1+\varrho)N$ tied at that bottom before selection.
One has $\varrho>1/2$. Otherwise the $\ge N/2$ higher survivors would produce
at least $N$ higher children at the next step, contradicting flatness.
In particular the fraction retained among the tied is in $[1/3,1/2]$.

Group children by their ancestors at $s=n_0$. Let $c_i$ be the fraction
of the tied children from ancestor $i$ and $u_i$ the corresponding
fraction in the entire neutral terminal population. On the flat event,
\begin{equation}\label{eq:35}
                    \sum_i(c_i-u_i)^2=o_{\Pr}(1).
\end{equation}
To prove it, assign independent Bernoulli half marks to the ancestors
at $s$, solely for the proof. These marks are inherited without
reassignment. Here the assignment time in \eqref{eq:30} and \eqref{eq:31} is $s=n_0$,
and for $j=t-1,t$,
\[
   \frac{j-s}{D^2}\ge\frac{T_1L^3-1}{D^2}\longrightarrow\infty .
\]
The same holds after subtracting $\lceil D^2\rceil$ from $j$.
At $t-1$ the bottom level, with its
height in moving coordinates, lies in a fixed compact set except with
arbitrarily small probability by \eqref{eq:14} and Section~\ref{sub:counts}. It contains at
least $(1+\varrho)N/2$ parents on the flat event, since the new bottom children
come solely from bottom parents taking step zero. The marked fraction
of these parents agrees with the reproductive fraction at $t-1$ up to
$o_{\Pr}(1)$ there by \eqref{eq:30}. To isolate this random atom use translates
of a Lipschitz tent of radius less than $\theta/2$ on the compatible
grid, with a finite uniform net of centres on the compact set. The scaled
mass of the atom is bounded below on this event. The independent
zero-step counts concentrate for both marked and total parents, since
the denominator is macroscopic. Hence the tied fraction of marks agrees
with that same reproductive fraction. Equation \eqref{eq:31} at $t$ with this same lag identifies
the full terminal marked fraction with $p_t^{\rm marked}$ up to
$o_{\Pr}(1)$. To compare it with $p_{t-1}^{\rm marked}$ apply
\eqref{eq:29} with $f=\phi$ from the common time
$t-1-\lceil D^2\rceil$ to both endpoints, for the marked and total
masses, and use the lower bound for $Z$. These estimates use intersections with the flat event only
after the unconditional probability bounds. Average the squared
difference of the two marked fractions over the independent marks.
It equals $\sum_i(c_i-u_i)^2/4$ conditional on the unmarked forest.
Boundedness proves \eqref{eq:35}.

Pass to a subsequence along which $(t_N-n_0)/L^3$ converges. By \eqref{eq:33}
for the neutral process
$\E\sum_i u_i^2(1-u_i)\to\beta(1-\beta)/2\ge3/32$,
since $1/4\le\beta\le1/2$. The flat event can lose at most $4c_*+o(1)$
from this expectation. The functional $\sum_i u_i^2(1-u_i)$ is uniformly
Lipschitz in the $\ell^2$ norm on probability vectors (bound its gradient
component by $5u_i$). By \eqref{eq:35} there is positive probability bounded away
from zero of a flat triple and some $c_i\in[\eta,1-\eta]$ for a fixed
$\eta>0$. Indeed if there is no such coordinate the functional is at
most $2\eta$.

Now use the following rule, specified before the forest is drawn.
Use neutral keys except at the deterministic generation $t_N$. There,
at the partially retained height, put the tied labels in a circle
ordered by their ancestor at $n_0$, consecutively within each family.
Take a uniformly rotated consecutive segment of the required size.
A single fresh independent uniform key gives the rotation. This is
a rule on labels, independent of every test mark, and the population
of heights is unchanged. Conditional on the preselection children,
the expected retained number of each family is identical to the
neutral expectation. The change of expected sum of squared family
fractions is the change in the sum of their variances. The neutral
sum of variances is $O(1/N)$ by hypergeometric sampling. On the
preselection configurations just found one circular variance is
bounded below by a positive constant. To see this, regard the tied
labels as equal arcs on a unit circle. The length of intersection of
an arc of length $c_i$ with a uniformly rotated arc of length
$\rho=\varrho/(1+\varrho)$ has first Fourier coefficient of modulus
$|\sin(\pi c_i)\sin(\pi\rho)|/\pi^2$. Its variance is bounded below
by the square of this modulus, and restricting rotations to the
discrete grid changes the first two moments by $O(1/N)$ by uniform
Lipschitz continuity. Multiply the overlap by $1+\varrho$ to convert to
fractions of all survivors. The set defined by the tied counts, a partially retained fraction
in $[1/3,1/2]$ and some $c_i\in[\eta,1-\eta]$ is measurable before
selection. Its probability is at least that of the stated event
in the neutral coupling. The rule never inspects $t_N+1$. On all other
configurations the variance loss is at most the neutral bound.

Along this subsequence the difference between the pair merger
probabilities for the circular and neutral rules has strictly positive
lower limit, since replacement sampling costs $O(1/N)$.
If desired a deterministic rotation fraction at this step can be fixed
for each $N$ by averaging. The order only uses genealogical labels
available at selection. This example explains the neutral-key
qualification for general lattice support. It makes no assertion
against any particular chronological tie order.

\section{Family sizes on short windows}\label{sec:windows}

Throughout this section use either fixed model of
Theorem~\ref{thm:integer}, or experiment II with its base law fixed.
In this section $\alpha$ denotes the speed of the chosen experiment,
namely $\pi^2 a$ in I and $\alpha_U$ from \eqref{eq:4} in II. A window starts at or
after $n_0$ on a fixed bounded cubic horizon.

\subsection{Two ways to observe a family}
Consider first the sample drawn at $\tau_N$ and an earlier window
$[s,t)$, with $s<t\le\tau_N$. Let $K_{t,\tau_N}^{(k)}$ denote the
conditional distribution given $\cF_t$ of the ordered ancestral ranks
at $t$, including coincidences. It is the conditional expectation of
the falling-factorial expression in the introduction over the future forest.
For instance the probability that a pair is distinct at $t$ and
merged at $s$ is
\[
 \E\sum_{i\ne j}K_{t,\tau_N}^{(2)}(i,j)
                  \one_{\{a_{s,t}(i)=a_{s,t}(j)\}} .
\]
For the walk we record a merger at its parent generation, so $[s,t)$
includes the earlier endpoint. To include a bounded test of the later
sampled partitions, insert that test inside the conditional expectation
defining the weights. The marking argument evaluates the resulting joint
probabilities after summation over ranks.

Now draw a uniform sample \emph{at the later cut} $t$. Write
$x_i=D_i/N$ for the fractions there descended from individuals at $s$.
For fixed $h>0$ put $t-s=hL^3+O(1)$, allowing bounded rounding.
By Theorems~\ref{thm:integer} and~\ref{thm:continuous} and
Proposition~\ref{prop:triangle}, for fixed $j\ge2$
and $\beta=e^{-\alpha h}$,
\[
 \begin{aligned}
  \E\sum_i x_i^j &\longrightarrow
     P_\beta(j)=\frac{\Gamma(j-\beta)}{\Gamma(j)\Gamma(1-\beta)},\\
  \E\sum_{i\ne j} x_i^2x_j^2 &\longrightarrow
     P_\beta(2,2)=\frac{\beta(1-\beta)^2}{6}.
 \end{aligned}
\]
Indeed the left sides are the probabilities with replacement of a
single block and of two specified distinct pairs, respectively.
The replacement cost vanishes. These limits are uniform over
deterministic $s\in[n_0,n_0+TL^3]$ for each fixed bound on the rounding.
Otherwise a violating sequence would have a subsequence with
$(s-n_0)/L^3$ convergent, and the theorems would apply to that
subsequence on a fixed enlarged horizon.

\subsection{The pair-weighted intensity}
Taking $N\to\infty$ and then $h\downarrow0$ gives
\begin{equation}\label{eq:intensity}
h^{-1}\E\sum_i x_i^2\delta_{x_i}
       \ \Longrightarrow\ \alpha\,dx\quad\text{on }[0,1].
\end{equation}
For any integer $r\ge0$, the $r$th moment after the first limit is
$h^{-1}P_\beta(r+2)$. By \eqref{eq:33} this tends to $\alpha/(r+1)$, including
the mass test $r=0$. Polynomial approximation on the compact interval
proves \eqref{eq:intensity}. Replacing $x_i^2$ by $(D_i)_2/(N)_2$ costs
$(1-\sum_i x_i^2)/(N-1)$ in total before rescaling. Thus the rescaled
contribution below $\varepsilon\in(0,1)$ tends to $\alpha\varepsilon$.
The probability of at least two distinct families with fractions above
$\varepsilon$ is at most
$\varepsilon^{-4}\E\sum_{i\ne j}x_i^2x_j^2$, of order
$O_\varepsilon(h^2)$ after the first limit.

Away from zero the resulting family intensity is
$\alpha x^{-2}\,dx$, equivalently $\alpha w^{-2}\,dw$ for
$w=x/(1-x)$. The pair-weighted limit has no atom at one.
This conclusion concerns descendant fractions measured at the end of
a window. It gives no point-process limit for spatial pioneers at the
tip of the front.

\subsection{A slowly refining mesh for one terminal sample}
We next obtain conditional rates for successive windows using one
sample throughout. It matters here that the first approximation is
to the \emph{exact} coalescent transition at a fixed window length.

Fix $M\ge2$, take $h=T/M$, $\beta=e^{-\alpha h}$ and divide the
scaled horizon into $M$ equal windows, rounding the cuts by bounded
amounts when needed. Use the endpoints $n_0$ and $n_0+TL^3$ with the
same rounding convention. For every fixed sample size the law of
the whole array of sampled partitions converges in total variation
to the coalescent array on this finite space by \sect{genealogy}. Choose increasing
integers $N_M$ so that for every $N\ge N_M$ we have $L\ge M^2$,
the array distance is at most $M^{-4}$ for every $k\le M$, and
\[
 \begin{aligned}
  \sup_s\max_{2\le j\le M+2}
     \left|\E\sum_i x_i^j-P_\beta(j)\right| &\le M^{-4},\\
  \sup_s\left|\E\sum_{i\ne j}x_i^2x_j^2-P_\beta(2,2)\right|
     &\le M^{-4}.
 \end{aligned}
\]
The suprema range over deterministic $s\in[n_0,n_0+TL^3]$,
with each family measured over a window of length $hL^3+O(1)$
for a fixed rounding bound. We use the same bound in the array
approximation, which is uniform by the moving-cut statements.
Existence follows from the fixed-$M$ limits, with only finitely many
tests for each $M$.

Only now let $M=M(N)$ tend to infinity, taking the largest $M$ with
$N_M\le N$. For each fixed $j$ we can expand
\[
 P_\beta(j)=\frac{\alpha h}{j-1}+O_j(h^2),\qquad
 P_\beta(2,2)=\alpha^2h^2/6+O(h^3).
\]
In particular $P_\beta(2)=1-e^{-\alpha h}$ differs from $\alpha h$
by $-\alpha^2 h^2/2+O(h^3)$. That Taylor error is larger than
$M^{-4}$ for large $M$. The bounds above give \eqref{eq:intensity} along this mesh
as well, since $M^{-4}/h\to0$.

A physical mesh interval has length $\Delta=hL^3+O(1)$ with
$L^2\ll\Delta\ll L^3$. When $b$ blocks remain, the conditional
probability that a specified $j$ of them alone merge in the next
backward interval, given the partition history already observed, is
\begin{equation}\label{eq:mesh}
\alpha(\Delta/L^3) I_{bj}+o(\Delta/L^3)
\end{equation}
in mean absolute error on histories with $b$ blocks. Two distinct
nonsingleton groups have probability $o(\Delta/L^3)$ in the same
sense. To see this, write $P_H,Q_H$ for the two history marginals
and $P',Q'$ for their next-step kernels. Then
\[
 \begin{aligned}
 \E_{P_H}\|P'-Q'\|_{\rm TV}
 &\le \|P_HP'-Q_HQ'\|_{\rm TV}+\|P_H-Q_H\|_{\rm TV}\\
 &\le 2M^{-4}.
 \end{aligned}
\]
Here $Q'$ is the coalescent transition on the last observed state,
defined on every history. The inequality follows by inserting
$P_HQ'$ and projecting the full array. The first-order expansion of
$Q'$ has error $O_k(h^2)$ uniformly over states, by~\eqref{eq:33}.
Rounding contributes $O_k(L^{-3})$ per step. The sum of all errors
is $O_{k,T}(M^{-3}+M^{-1}+ML^{-3})=o(1)$.
This proves \eqref{eq:mesh} also against bounded tests of the observed histories.
It yields neither uniformity over individual rank configurations
nor a rate for every prescribed mesoscopic mesh.

Equivalently the limiting partition process has the Poisson construction
with intensity $\alpha\,dt\,x^{-2}dx$ on time and $0<x<1$.
Mark each block independently with probability $x$ and merge the
marked blocks if at least two were marked. For a specified group the
test $x^j(1-x)^{b-j}$ gives \eqref{eq:rate}, and the total effective intensity is
finite by the pair bound \cite{Pitman}.

\section{Examples and finite checks}\label{sec:examples}

\subsection{A nonlattice atomic law}
Take two children and the uniform displacement on $\{0,1,\sqrt2\}$.
The function $u\kappa'(u)-\kappa(u)$ increases from $-\log 2$ to
$\log(3/2)$, so the critical tilt is interior. Ties have positive
probability and every finite convolution is finitely supported.
Arbitrarily small translations can produce mutually singular measures.
Nonetheless Theorem~\ref{thm:integer} applies. In
Section~\ref{sub:thresholds}, a singleton costs $o(D^{-1})$ in the
first block and the remaining reversed path must survive with
probability $O(D^{-1})$. Their product is the needed $o(D^{-2})$.

\subsection{An unbounded count with empty families}
Let $\Pr(\xi=0)=17/21$ and
$\Pr(\xi=4^j)=(4/3)8^{-j}$ for $j\ge1$. Independently take
$\Pr(X=r)=3\cdot4^{-r-1}$ for $r=0,1,\ldots$. Geometric summation
gives $m=4/3$, $\E\xi^{5/4}<\infty$ and $\E\xi^2=\infty$.
At $\theta=\log2$ one has $\kappa(\theta)=\theta$ and
$\kappa'(\theta)=1$, even though $\E e^{2\theta X}=\infty$.
Under the tilt, $W=(r-1)\theta$ has probabilities $2^{-r-1}$.
Its variance is $2\theta^2$, so the speed with neutral keys is
$2\pi^2(\log2)^2$. This example uses both the count and displacement
moment ranges in the theorem.

\subsection{A heavy left tail with no second moment at the tilt}
Take two children and the density
\[
f(x)=\tfrac12 e^{-x}\one_{x\ge0}
             +\tfrac12(1-x)^{-2}\one_{x<0}.
\]
It is continuous and bounded, with infinite negative-part mean. At $u=1/2$, $M(u)=\E e^{uX}=1+m_-$ with
\[
m_-=\tfrac12\int_0^\infty e^{-y/2}(1+y)^{-2}dy
    \ge \tfrac12\left(\tfrac34\cdot\tfrac13+
                  \tfrac12\cdot\tfrac16+\tfrac13\cdot\tfrac16\right)
    =7/36 .
\]
Use $[0,1/2],[1/2,1],[1,2]$, the tangent bound for the exponential on the first two,
and $e<3$ on the third. Also $M'(1/2)\le2$. Thus
$u\kappa'(u)\le36/43<\log(43/18)\le\kappa(u)$ there (use the first two positive terms
of $2\operatorname{arctanh}(25/61)$).

The difference $u\kappa'(u)-\kappa(u)$ increases strictly for $0<u<1$ and tends to
infinity as $u\uparrow1$ by the simple pole of $M$. Consequently $1/2<\theta<1$ and
$\E e^{2\theta X}=\infty$. In particular an untruncated one-child second-moment
argument would fail. In \eqref{eq:12} we clip each weight before taking the power,
and in Section~\ref{sec:wave} the generating function controls the
nonlinear remainder. The proof of tightness of the lowest count quantiles uses a displacement
floor, so the infinite negative mean creates no missing moment assumption.

\subsection{A finite example with a fixed ceiling}
Take increments $-1,0,1$ with probabilities $1/4,1/4,1/2$. From $2$
the next position belongs to $[-1,3]$ with probability one. Raise
the start and the lower threshold by one, keeping the ceiling fixed.
The probability falls to $1/2$ because the $+1$ step now crosses the
ceiling. This is why the translation in Section~\ref{sub:thresholds} must also
account for visits to the upper edge.

\subsection{Scope of the finite checks}
Using integer and rational arithmetic, \texttt{verify.py} checks the rates
in \eqref{eq:rate} through 64 blocks and the restriction recursion
from $b+1$ to $b$ for $2\le b\le63$. It enumerates 41,616 ordered
pairs of four-rank binary parent maps and checks all assignments
for each of the 256 distinct compositions. Through seven labels it checks normalization of
\eqref{eq:33} at three parameters, a two-step composition and the
derivative at the identity. Further tests cover the moments in
\sect{windows} at six rational parameters, both ceiling translations
and signed errors for 3,125 threshold sequences, 1,728 finite
half-line examples for Theorem~\ref{thm:continuous}, selected coefficients
in \eqref{eq:21} and the inequalities for the density above.

Additional exact tests cover births with empty families, the shortage
bound, ranking and hypergeometric tie moments, fractional cutoffs,
reverse survival, synthetic lattice sources, batch truncation and
the circular tie rule. The partition calculation tests specified
groups, including two specified pairs.

Floating-point diagnostics evaluate the residual of the modes in
\eqref{eq:20}, the translated saturation integral in \eqref{eq:24}
and the three expressions for the rate in \eqref{eq:4}. Finite
differences perturb the lower endpoint alone, or the upper endpoint
and potential together. The illustrative input $a=2\log2$ belongs to
the deterministic two-child base. The limiting mean in
Section~\ref{sec:counter} is different. No numerical tolerance or
computed choice of subsequence enters the proof.

\clearpage
\section{Formalization}\label{sec:formal}
Across its 489 theorems and 285 definitions, the archived Lean~4
companion records only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound} as axiom dependencies.

The Lean~4 theorem \texttt{pure\_log\_law} gives an unconditional construction
of an offspring law with $\xi\ge2$ satisfying $\E[\xi(\log\xi)^r]<\infty$
for every $0\le r<2$ and $\E[\xi(\log\xi)^2]=\infty$.
It makes no assertion about the genealogy of this law.

Separately, \texttt{theoremC\_all\_orders} derives both Gaussian pair
limits of Theorem~\ref{thm:failure} for one law on this boundary under
all reorderings of children that preserve parentage. It assumes a batch
parameter density on $[4/5,9/10]$, the corresponding strip data
for~\eqref{eq:4}, continuity of $\alpha_U$ for $a>0$ and, for each
bounded base law $\xi_0\ge2$, the fair-colour log limits on a countable
grid in both experiments. Specifically, for the terminal fraction $X_N$
descended from independent fair red marks at $n_0$, the input is
\[
 \lim_{N\to\infty}\E\log(1+xX_N)
   =\beta^{-1}\log\big((1+(1+x)^\beta)/2\big)
\]
for $x$ a sum of two elements of $\{0,1,1/2,1/3,\ldots\}$ at age
$\lfloor L^3\rfloor$. Here $\beta$ is the exponential of minus the
respective rate for the base mean. Analytically this follows from
\eqref{eq:32} with $z=(1+x,1)$, the marking variance estimate in
\sect{genealogy} and the terminal substitution~\eqref{eq:31}.
The two constructions need not give the same witness.
Theorem~\ref{thm:speeds} is entirely analytic.

For finite samples Lean verifies the full Bolthausen--Sznitman partition
generator with rates~\eqref{eq:rate} and diagonal $-(b-1)$ for $b\ge1$.
For the walk it proves a finite renewal identity for the source in
\sect{wave} and, in the nonlattice case, bounds $\E\cos(tW_0-c)$
strictly below one uniformly on compact sets of $(t,c)$ with $t\ne0$.

For an inherited colour write $C$ and $p$ for its count and reproductive fractions.
Given the compact-test, integrability, positivity and two count-tail
hypotheses on the same event $G$, Lean derives
$\E[\one_G |C-p|]\to0$. For measurable process data this gives the
restricted $L^1$ estimate in \eqref{eq:31}.
For normalized finite laws of parent maps and $1\le k\le N$, Lean
bounds the error in each specified joint word probability by
$\binom{k}{2}/N$ when independent draws replace a single uniform
sample without replacement across all cuts.
It derives joint convergence given the empirical log limits and the
transform and moment identities for the limiting marked histories.

Weak convergence of the selected systems and the required
infinite-population limits remain analytic.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript preparation and editing.

\end{document}